\documentclass[12pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\BUC}{\mathrm{BUC}}
\newcommand{\mathbox}[1]{\mathord{\displaystyle #1}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\PV}{\operatorname{PV}}

\title{Exponential spreading and bistable front delay\\ in a fractional Lotka--Volterra system}
\author{}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study a strongly competitive Lotka--Volterra system in $\R^n$ with diffusion of order $2s$, where $0<s<1$. When both initial densities have compact support, we determine their limiting profiles on the exponential scale set by the larger growth rate. The profile coefficients are exponentially weighted time integrals of the population masses. For unequal growth rates we obtain the asymptotic radius of each level of the faster growing species. For equal rates both densities stay uniformly positive on every fixed rescaled annulus. We also prove uniqueness up to translation of the monotone bistable wave and compute the leading terms of both tails. When the second species initially has density one throughout space, we characterise the parameters for which some compactly supported introduction of the first species succeeds. At nonpositive wave speed every such introduction dies out exponentially. For successful invasion in dimensions $n\ge2$, the delay relative to the planar wave has order $t^{1-2s}$, $(\log t)^2$ or $\log t$ according as $2s<1$, $2s=1$ or $2s>1$. In one dimension with $2s>1$, the two fronts converge uniformly to fixed translates of the wave. For two compactly supported initial densities, if the faster growing species also invades its competitor at positive speed, its limiting profile holds throughout space and the competitor decays exponentially.
\end{abstract}


\section{Introduction and main results}
How far does a population introduced in a bounded region spread when its competitor is initially confined to a bounded region as well? How do the level sets change if the competitor is already present at its carrying capacity throughout space? Far from two bounded initial supports, both species grow at nearly their intrinsic rates while their densities remain small. In a habitat occupied by the resident species, strong competition makes the per capita growth rate of a rare invader negative.

Fix a spatial dimension $n\in\N=\{1,2,\ldots\}$, a fractional exponent $s\in(0,1)$, diffusion and growth parameters $d,r>0$, and competition coefficients $a,b>1$. Write
\begin{equation}\label{eq:parameters}
\nu=2s,\qquad m=n+2s,\qquad c_{n,s}=\frac{4^s\Gamma(n/2+s)}{\pi^{n/2}|\Gamma(-s)|},
\end{equation}
where $\Gamma$ is the Gamma function. The symbol $|x|$ denotes the Euclidean norm of $x\in\R^n$. Let $C_b^2(\R^n)$ consist of the twice continuously differentiable functions that are bounded together with their first and second derivatives. For $f\in C_b^2(\R^n)$ define
\begin{equation}\label{eq:operator}
Lf(x)=(-\Delta)^sf(x)=c_{n,s}\PV\int_{\R^n}\frac{f(x)-f(y)}{|x-y|^{n+2s}}\,dy
\quad\text{for }x\in\R^n.
\end{equation}
Here $\PV$ is the Cauchy principal value. We use the Fourier convention for which the symbol of $L$ is $|\xi|^{2s}$.

Let $u(t,x)$ and $v(t,x)$ denote the two population densities. We consider
\begin{equation}\label{eq:system}
\begin{cases}
u_t+dLu=ru(1-u-av),\\
v_t+Lv=v(1-v-bu),
\end{cases}
\quad\text{for }t>0,\ x\in\R^n,
\end{equation}
with initial values
\begin{equation}\label{eq:data}
u(0,x)=u_0(x),\qquad v(0,x)=v_0(x)
\quad\text{for }x\in\R^n.
\end{equation}
Write $C_c(\R^n)$ for the space of continuous functions with compact support. When both species start in bounded regions we assume
\begin{equation}\label{eq:compact-data}
u_0,v_0\in C_c(\R^n),\qquad 0\le u_0,v_0\le1,\qquad u_0\not\equiv0,\quad v_0\not\equiv0.
\end{equation}
Let $X=\BUC(\R^n)$ be the space of bounded uniformly continuous functions with its supremum norm. For $D>0$, write $P_D(t)=e^{-DtL}$ for the fractional heat semigroup on $X$. A mild solution is a pair in $C([0,\infty);X^2)$ satisfying
\begin{equation}\label{eq:mild}
\begin{aligned}
u(t,\cdot)&=P_d(t)u_0+\int_0^tP_d(t-\tau)\bigl[ru(\tau,\cdot)(1-u(\tau,\cdot)-av(\tau,\cdot))\bigr]\,d\tau,\\
v(t,\cdot)&=P_1(t)v_0+\int_0^tP_1(t-\tau)\bigl[v(\tau,\cdot)(1-v(\tau,\cdot)-bu(\tau,\cdot))\bigr]\,d\tau
\end{aligned}
\end{equation}
for $t\ge0$, with Bochner integrals in $X$. For $(u_0,v_0)\in X^2$ with values in $[0,1]^2$, Lemma~\ref{lem:wellposedness} in Section~\ref{sec:prelim} gives a unique global mild solution with $0\le u,v\le1$.

Introduce the species index $i\in\{1,2\}$ and set
\begin{equation}\label{eq:species-notation}
(w_1,w_2)=(u,v),\qquad (\rho_1,\rho_2)=(r,1),\qquad (D_1,D_2)=(d,1),\qquad (\alpha_1,\alpha_2)=(a,b).
\end{equation}
For $j=3-i$, the $i$th equation is
\[
\partial_t w_i+D_iLw_i=\rho_iw_i(1-w_i-\alpha_iw_j)
\quad\text{for }t>0,\ x\in\R^n.
\]

For population vectors $z=(z_1,z_2)$ we use the componentwise order and the norm $|z|=\max\{|z_1|,|z_2|\}$. In physical space we write $B_R(x_0)=\{x\in\R^n:|x-x_0|<R\}$ for $x_0\in\R^n$ and $R>0$. We abbreviate $B_R(0)$ to $B_R$ and write
\[
\mathbb S^{n-1}=\{e\in\R^n:|e|=1\},\qquad B_R=\{x\in\R^n:|x|<R\}\quad\text{for }R>0.
\]

\subsection{Two populations with compact support}
For classical diffusion, Peng, Wu and Zhou \cite{PengWuZhou2021} studied strong competition both when the two species start in bounded regions and when one species is already established throughout space. Their estimates distinguish the advance into empty space from the motion of the interface between the species. For scalar Fisher--KPP equations with fractional diffusion, Cabr\'e and Roquejoffre \cite{CabreRoquejoffre2013} identified the exponential spreading rate. Roquejoffre and Tarfulea \cite{RT} obtained gradient estimates and asymptotic symmetrisation of level sets. For \eqref{eq:system} with \eqref{eq:compact-data}, we ask which of the two densities has a positive limit at a fixed nonzero point in the rescaled variables. The answer depends on the growth rates and on the following integrals of the population masses.

Write $\rho=\max\{r,1\}$ and $\ell(t)=e^{\rho t/m}$ for $t\ge0$. Under \eqref{eq:compact-data} put
\begin{equation}\label{eq:mass-coeff}
 A_i=c_{n,s}D_i\int_0^\infty e^{-\rho_i t}
       \int_{\R^n} w_i(t,x)\,dx\,dt
 \quad\text{for }i=1,2.
\end{equation}
The mass bound \eqref{eq:mass-est} in Section~\ref{sec:outer} gives $A_i<\infty$, and \eqref{eq:compact-data} and continuity at $t=0$ give $A_i>0$. Define
\[
 E_{i,\theta}(t)=\{x\in\R^n:w_i(t,x)\ge\theta\},\qquad
 R_{i,\theta}(t)=\sup\bigl(\{|x|:x\in E_{i,\theta}(t)\}\cup\{0\}\bigr)
\]
for $t\ge0$ and $0<\theta<1$. For $z\ge0$ put
\begin{equation}\label{eq:profile-explicit}
 \Pi_i(z)=\frac{A_i}{A_i+z^m},\qquad
 l_{i,\theta}=\left(\frac{A_i(1-\theta)}{\theta}\right)^{1/m}
 \quad\text{for }0<\theta<1.
\end{equation}

\begin{theorem}\label{thm:outer}
Assume \eqref{eq:compact-data} and $\rho_i>\rho_j$, where $j=3-i$. For every $\delta>0$,
\begin{equation}\label{eq:outer-main}
 \lim_{t\to\infty}\sup_{|y|\ge\delta}
 \bigl(|w_i(t,\ell(t)y)-\Pi_i(|y|)|+w_j(t,\ell(t)y)\bigr)=0.
\end{equation}
For $0<\theta<1$, $0<\varepsilon<l_{i,\theta}$ and $\rho_j/m<\kappa<\rho_i/m$, all sufficiently large $t$ satisfy
\begin{equation}\label{eq:outer-set}
 \{x:e^{\kappa t}\le |x|\le (l_{i,\theta}-\varepsilon)\ell(t)\}
 \subset E_{i,\theta}(t)\subset B_{(l_{i,\theta}+\varepsilon)\ell(t)}.
\end{equation}
In particular,
\begin{equation}\label{eq:outer-radius}
 \mathbox{R_{i,\theta}(t)/\ell(t)\to l_{i,\theta}}
 \quad\text{as }t\to\infty.
\end{equation}
If $\rho_j/m<\kappa_1<\kappa_2<\rho_i/m$, then
\begin{equation}\label{eq:annulus-main}
 \lim_{t\to\infty}\sup_{e^{\kappa_1t}\le |x|\le e^{\kappa_2t}}
 \bigl(1-w_i(t,x)+w_j(t,x)\bigr)=0.
\end{equation}
\end{theorem}

Suppose now that $r=1$. Let $Y=(Y_1,Y_2)$ be the positive solution on $\R$ of
\begin{equation}\label{eq:limit-ode}
 Y_i'=Y_i(1-Y_i-\alpha_iY_j),\qquad
 \lim_{\tau\to-\infty}e^{-\tau}Y_i(\tau)=A_i
 \quad\text{for }i=1,2,\ j=3-i.
\end{equation}
Lemma~\ref{lem:orbit} gives existence and uniqueness of $Y$. Denote the radial profiles by $\mathcal P_i$, the positive equilibrium of the kinetic system by $(p,q)$ and its component ratio by $k_1$. Thus
\begin{equation}\label{eq:coexistence-state}
 \mathcal P_i(z)=Y_i(-m\log z)\quad\text{for }z>0,\qquad
 p=\frac{a-1}{ab-1},\quad q=\frac{b-1}{ab-1},\quad k_1=\frac{q}{p}.
\end{equation}
\begin{theorem}\label{thm:persistence}
Assume \eqref{eq:compact-data} and $r=1$. For every $\delta>0$,
\begin{equation}\label{eq:equal-profile}
 \lim_{t\to\infty}\sup_{|y|\ge\delta}
 \sum_{i=1}^2 |w_i(t,e^{t/m}y)-\mathcal P_i(|y|)|=0.
\end{equation}
For every $0<\delta<M<\infty$,
\begin{equation}\label{eq:persistence-main}
 \liminf_{t\to\infty}\inf_{\delta e^{t/m}\le |x|\le M e^{t/m}}
 \min\{u(t,x),v(t,x)\}>0.
\end{equation}
As the rescaled radius decreases to zero, the profiles satisfy
\begin{equation}\label{eq:orbit-end}
 \lim_{z\downarrow0}(\mathcal P_1(z),\mathcal P_2(z))=
 \begin{cases}
 (1,0)&\text{if }A_2<k_1 A_1,\\
 (p,q)&\text{if }A_2=k_1 A_1,\\
 (0,1)&\text{if }A_2>k_1 A_1.
 \end{cases}
\end{equation}
\end{theorem}
In \eqref{eq:equal-profile} we first let $t\to\infty$ at fixed $|y|>0$. Equation~\eqref{eq:orbit-end} then describes the limit as $|y|\downarrow0$. To include fixed spatial points in a uniform profile estimate, we must also treat sequences $t_j\to\infty$ and $|x_j|/\ell(t_j)\to0$. When $d=1$, a pointwise bound on $v_0$ in terms of $u_0$ allows us to do so.

For $r\ge1$ and $q_0>0$, define
\begin{equation}\label{eq:ratio-parameters}
k_r=\frac{b-1}{ra-1},\qquad
\mu=\min\{r-1,b-1-(ra-1)q_0\}.
\end{equation}
For $0<q_0<k_r$, we have $\mu=0$ if $r=1$ and $\mu>0$ if $r>1$.

\begin{theorem}\label{thm:selection}
Assume \eqref{eq:compact-data}, $d=1$, $r\ge1$, and
\begin{equation}\label{eq:ratio-data}
v_0(x)\le q_0u_0(x)\quad\text{for }x\in\R^n
\end{equation}
for some $q_0\in(0,k_r)$. Then
\begin{equation}\label{eq:selection-main}
\lim_{t\to\infty}\sup_{|x|\le e^{\sigma t}}\bigl(|u(t,x)-1|+v(t,x)\bigr)=0
\quad\text{for every }0<\sigma<r/m.
\end{equation}
If $r>1$, then $\mu>0$ and
\begin{equation}\label{eq:uniform-extinction-main}
v(t,x)\le q_0e^{-\mu t}u(t,x)\le q_0e^{-\mu t}
\quad\text{for }t\ge0,\ x\in\R^n.
\end{equation}
If $r>1$, then \eqref{eq:outer-main} holds for $i=1$ with the supremum taken over all $y\in\R^n$. If $r=1$, then $A_2<k_1A_1$ and \eqref{eq:equal-profile} holds for all $y\in\R^n$ uniformly, with $(\mathcal P_1(0),\mathcal P_2(0))=(1,0)$. In this case $v$ tends to zero in the balls of \eqref{eq:selection-main} and stays bounded away from zero in each annulus of \eqref{eq:persistence-main} for all sufficiently large times.
\end{theorem}

\begin{corollary}\label{cor:proportional}
Let $d=r=1$, $\lambda>0$ and $f\in C_c(\R^n)$ with $f\not\equiv0$ and $0\le f\le\min\{1,\lambda^{-1}\}$. Take $(u_0,v_0)=(f,\lambda f)$. As $t\to\infty$, for every $0<\sigma<1/m$ the pair $(u,v)(t,\cdot)$ converges uniformly on $\{|x|\le e^{\sigma t}\}$ to
\begin{equation}\label{eq:proportional-main}
\begin{cases}(1,0),&\lambda<k_1,\\(p,q),&\lambda=k_1,\\(0,1),&\lambda>k_1.
\end{cases}
\end{equation}
For every $\sigma>1/m$, both components tend uniformly to zero on $\{|x|\ge e^{\sigma t}\}$. The bound \eqref{eq:persistence-main} holds in all three cases.
\end{corollary}

\subsection{Bistable waves and invasion of a resident population}
Gui and Zhao \cite{GuiZhao2015} studied scalar bistable waves for the fractional Laplacian. Fang and Zhao \cite{FangZhao2015} established an existence theorem for ordered semiflows, and Ding, Li and Liang \cite{DingLiLiang2025} treated waves and terraces for scalar time-periodic fractional equations. For Lotka--Volterra competition with convolution dispersal, Zhang, Ma and Li \cite{ZML} used a sliding argument to study wave speeds. Related elliptic questions include segregation under strong competition \cite{VerziniZilio2014} and positive solutions with fractional diffusion \cite{AlvesPimentaSuarez2017}.

In dimension one, a travelling wave of speed $c\in\R$ is a mild solution $(u,v)(t,x)=(U(x-ct),V(x-ct))$ of \eqref{eq:system} with continuous profiles $U,V:\R\to[0,1]$ satisfying
\begin{equation}\label{eq:wave-endstates}
 (U,V)(-\infty)=(1,0),\qquad (U,V)(+\infty)=(0,1).
\end{equation}
We call it monotone if $U$ is nonincreasing and $V$ is nondecreasing. Write $b_s=c_{1,s}/\nu$, and define the vectors
\begin{equation}\label{eq:tail-vectors}
 B^+=b_s\left(\frac{d}{r(a-1)},1+\frac{bd}{r(a-1)}\right),\quad
 B^-=b_s\left(\frac dr+\frac{a}{b-1},\frac1{b-1}\right).
\end{equation}

\begin{theorem}\label{thm:wave}
For every $0<s<1$, $d,r>0$ and $a,b>1$, a monotone wave exists. Any two monotone waves have the same speed $c$ and their profiles agree up to a common translation. The functions $U,V$ are smooth, $U'<0<V'$ on $\R$, and
\begin{equation}\label{eq:wave-tails}
 \lim_{\xi\to+\infty}\xi^\nu(U,1-V)(\xi)=B^+,\qquad
 \lim_{\xi\to-\infty}|\xi|^\nu(1-U,V)(\xi)=B^-.
\end{equation}
With $s,d,r$ fixed, $c$ is strictly decreasing in $a$ for fixed $b$ and strictly increasing in $b$ for fixed $a$. If $d=r$, then $\operatorname{sgn}c=\operatorname{sgn}(b-a)$.
\end{theorem}

We normalise $U(0)=1/2$. For the resident population problem assume
\begin{equation}\label{eq:resident-data}
 u_0\in C_c(\R^n),\qquad 0\le u_0\le1,\qquad v_0\equiv1 .
\end{equation}
By successful invasion we mean
\begin{equation}\label{eq:successful}
 (u,v)(t,\cdot)\to(1,0)\quad\text{locally uniformly in }\R^n
 \quad\text{as }t\to\infty .
\end{equation}
Set $z=(u,1-v)$, $Z=(U,1-V)$ and $\beta=(1,1)$. Define
\[
 E^z_{i,\theta}(t)=\{x:z_i(t,x)\ge\theta\}
 \quad\text{for }t\ge0,\quad i=1,2,\quad 0<\theta<1.
\]
For scalar equations with fractional diffusion, Ma, Niu and Wang \cite{MNW} identified the spreading speed of an invading solution with the planar wave speed. To locate $E^z_{i,\theta}(t)$ relative to the sphere of radius $ct$, we compare the fractional Laplacians of $Z_i(|x|-R)$ and $Z_i(x\cdot e-R)$ at $x=|x|e$, where $e\in\mathbb S^{n-1}$. The size of the difference near $|x|=R$ determines the time scale of the delay. For $R\ge2$ put
\begin{equation}\label{eq:rate}
 \omega(R)=
 \begin{cases}
 R^{-\nu}&\text{if }n=1\text{ or }\nu<1,\\
 R^{-1}\log R&\text{if }n\ge2,\ \nu=1,\\
 R^{-1}&\text{if }n\ge2,\ \nu>1,
 \end{cases}
 \qquad H(t)=\int_2^{2+t}\omega(R)\,dR\quad\text{for }t\ge0.
\end{equation}

Let $(\widehat u,\widehat v)$ denote the spatially homogeneous solution of \eqref{eq:system} with initial value $(1,1)$. Thus the two components solve the ordinary differential equations obtained by dropping the diffusion terms.

\begin{theorem}\label{thm:resident}
Assume \eqref{eq:resident-data}.

\smallskip\noindent\textup{(i)} If $c\le0$, there exist $C_{1},\gamma>0$ such that
\begin{equation}\label{eq:resident-ext}
 \|u(t,\cdot)\|_\infty+\|1-v(t,\cdot)\|_\infty\le C_{1}e^{-\gamma t}
 \quad\text{for }t\ge0.
\end{equation}

\noindent\textup{(ii)} Suppose $c>0$. For each $0<\theta<1$ there are $K_1>K_2>0$, $K_3>0$ and $T_\theta>0$ such that for $i=1,2$,
\begin{equation}\label{eq:res-upper}
 E^z_{i,\theta}(t)\subset B_{ct-K_2 H(t)+K_3}
 \quad\text{for }t\ge T_\theta .
\end{equation}
If \eqref{eq:successful} holds, then, after increasing $T_\theta$ if necessary,
\begin{equation}\label{eq:res-lower}
 B_{ct-K_1 H(t)-K_3}\subset E^z_{i,\theta}(t)
 \quad\text{for }t\ge T_\theta,\quad i=1,2.
\end{equation}
There exist $\eta_*\in(0,1)$ and $L_*>0$, depending only on $n,s,d,r,a,b$, such that \eqref{eq:successful} holds if and only if there are $t_0\ge0$ and $x_0\in\R^n$ with $z(t_0,x)\ge(1-\eta_*)\beta$ for every $x\in\overline B_{L_*}(x_0)$.

\smallskip\noindent\textup{(iii)} Successful invasion occurs for some $u_0$ in \eqref{eq:resident-data} if and only if
\begin{equation}\label{eq:invasion-possible}
 c>0\quad\text{and}\quad
 \lim_{t\to\infty}(\widehat u(t),\widehat v(t))=(1,0).
\end{equation}
\end{theorem}

Part \textup{(ii)} tests a given $u_0$, whereas part \textup{(iii)} concerns the existence of at least one such $u_0$. If $r=1$, put $J=\widehat v/\widehat u$. Then $J(0)=1$ and $(\log J)'=(a-1)\widehat u(J-k_1)$. As in the proof of Theorem~\ref{thm:persistence}, the homogeneous solution tends to $(1,0)$ precisely when $1<k_1$, or equivalently $b>a$. Thus for $d=r=1$, Theorem~\ref{thm:wave} reduces \eqref{eq:invasion-possible} to $b>a$.

Under \eqref{eq:successful}, \eqref{eq:res-upper} and \eqref{eq:res-lower} hold for every fixed $\theta\in(0,1)$. Since $H(t)=o(t)$, they imply $z(t,x)\to\beta$ uniformly for $|x|\le(c-\varepsilon)t$ and $z(t,x)\to0$ uniformly for $|x|\ge(c+\varepsilon)t$ as $t\to\infty$, for $0<\varepsilon<c$. If $H(t)\to\infty$, then $ct-|x|$ lies between positive multiples of $H(t)$ whenever $z_i(t,x)=\theta$ and $t$ is sufficiently large. For the inner bound on $|x|$, apply \eqref{eq:res-lower} at a level strictly between $\theta$ and $1$. Integration in \eqref{eq:rate} gives the following orders of $H(t)$.
\[
\begin{array}{c|ccc}
 &0<s<1/2&s=1/2&1/2<s<1\\ \hline
 n=1&t^{1-2s}&\log t&\text{bounded}\\
 n\ge2&t^{1-2s}&(\log t)^2&\log t
\end{array}
\]
For $n=1$ and $s>1/2$, \eqref{eq:res-upper} and \eqref{eq:res-lower} place the levels within a bounded distance of $ct$. In higher dimensions the singular integral also includes displacements orthogonal to the direction of propagation. Patrizi and Vaughan \cite{PV} studied the relation between fractional Laplacians in different dimensions and curvature in phase transition problems. In our setting, Lemma~\ref{lem:radial-defect-bound} gives a positive lower bound proportional to $\omega(R)$ for the difference of the two fractional Laplacians on $\big||x|-R\big|\le A$ for each fixed $A>0$. Together with stability at the end states, this bound yields the term $-K_2H(t)$ in \eqref{eq:res-upper}.

In dimension one, when $\nu>1$, the solution converges to a fixed translate on each side. The initial function $u_0$ may be asymmetric.

\begin{theorem}\label{thm:phase}
Let $n=1$, $1/2<s<1$ and $c>0$. Under \eqref{eq:resident-data} and \eqref{eq:successful} there are unique $x_*,h_*\in\R$ such that
\begin{equation}\label{eq:phase}
 \lim_{t\to\infty}\sup_{x\in\R}
 |z(t,x)-Z(|x-x_*|-ct-h_*)|=0 .
\end{equation}
\end{theorem}
In the coordinates $x-ct$ on the right and $-x-ct$ on the left, the shifts are $h_*+x_*$ and $h_*-x_*$, respectively. For $i=1,2$ and $0<\theta<1$, let $\xi_{i,\theta}$ be the unique number such that $Z_i(\xi_{i,\theta})=\theta$. Then
\begin{equation}\label{eq:phase-levels}
 \sup_{\{x:z_i(t,x)=\theta\}}
 \left|\,|x-x_*|-ct-h_*-\xi_{i,\theta}\right|\to0
 \quad\text{as }t\to\infty,\quad i=1,2 .
\end{equation}
Indeed, for $\varepsilon>0$ we have $Z_i(\xi_{i,\theta}-\varepsilon)>\theta>Z_i(\xi_{i,\theta}+\varepsilon)$. By \eqref{eq:phase} and monotonicity of $Z_i$, every point with $z_i(t,x)=\theta$ satisfies $\big||x-x_*|-ct-h_*-\xi_{i,\theta}\big|<\varepsilon$ for all large $t$. Continuity in $x$ gives at least one such point on either side of $x_*$.

\subsection{When the faster species invades}
Return to \eqref{eq:compact-data}. For $c>0$ the lower comparison constructed in the proof of Theorem~\ref{thm:resident}\,\textup{(ii)} applies whenever $0\le z\le\beta$ and, at some $t_0\ge0$, $z(t_0,\cdot)\ge(1-\eta_*)\beta$ on a closed ball of radius $L_*$. For compactly supported initial densities this inequality may first be available far from both supports. The first species can then spread back towards the origin.

\begin{theorem}\label{thm:aligned}
Assume \eqref{eq:compact-data} and $c>0$. If $r>1$, then
\begin{equation}\label{eq:aligned}
 \lim_{t\to\infty}\sup_{x\in\R^n}
 |u(t,x)-\Pi_1(|x|/\ell(t))|=0,\qquad
 \|v(t,\cdot)\|_\infty\le C_{2} e^{-\gamma t}\quad\text{for }t\ge0
\end{equation}
for some $C_{2},\gamma>0$. In particular, for $0<\theta<1$ and $0<\varepsilon<l_{1,\theta}$,
\[
 B_{(l_{1,\theta}-\varepsilon)\ell(t)}
 \subset E_{1,\theta}(t)\subset B_{(l_{1,\theta}+\varepsilon)\ell(t)}
 \quad\text{for all sufficiently large }t.
\]
If $r=1$ and $A_2<k_1 A_1$, then
\begin{equation}\label{eq:aligned-equal}
 \lim_{t\to\infty}\sup_{x\in\R^n}
 \sum_{i=1}^2 |w_i(t,x)-\mathcal P_i(|x|/\ell(t))|=0,
\end{equation}
where the values at zero are given by \eqref{eq:orbit-end}.
\end{theorem}

Theorem~\ref{thm:aligned} allows arbitrary $d>0$ and disjoint initial supports. For instance, $d=r>1$ and $b>a$ imply $c>0$ by Theorem~\ref{thm:wave}. We use \eqref{eq:outer-main} or \eqref{eq:equal-profile} to find, for each sufficiently distant centre $x$, a time $t_x$ at which $z(t_x,\cdot)\ge(1-\eta_*)\beta$ on $\overline B_{L_*}(x)$. The bound \eqref{eq:seed-centre} at later times depends on the elapsed time and is uniform in $x$.

\section{Heat kernel estimates and comparison}\label{sec:preliminaries}\label{sec:prelim}

On $X^2$ we take the maximum of the two component norms. For $t>0$ let $p_s(t,\cdot)$ be the fractional heat kernel, with Fourier transform $e^{-t|\xi|^{2s}}$. For $D>0$ the semigroup $P_D$ acts by convolution,
\begin{equation}\label{eq:semigroup-definition}
 P_D(t)f(x)=\int_{\mathbb R^n}p_s(Dt,x-y)f(y)\,dy
 \quad\text{for }t>0,\ x\in\mathbb R^n,\ f\in X.
\end{equation}
We set $P_D(0)f=f$.

\begin{lemma}\label{lem:semigroup}
The kernel $p_s$ is positive and continuous on $(0,\infty)\times\mathbb R^n$. It has mass one and satisfies the convolution identity
\begin{equation}\label{eq:kernel-semigroup}
 \int_{\mathbb R^n}p_s(t,y)\,dy=1,
 \qquad
 p_s(t,\cdot)*p_s(\tau,\cdot)=p_s(t+\tau,\cdot)
 \quad\text{for }t,\tau>0.
\end{equation}
There exists $C_{3}\ge1$, depending only on $n$ and $s$, such that
\begin{equation}\label{eq:stable-kernel-bounds}
 C_{3}^{-1}\frac{t}{\bigl(t^{1/(2s)}+|x|\bigr)^m}
 \le p_s(t,x)\le
 C_{3}\frac{t}{\bigl(t^{1/(2s)}+|x|\bigr)^m}
 \quad\text{for }t>0,\ x\in\mathbb R^n.
\end{equation}
For each $D>0$, the operators $P_D(t)$ form a positive strongly continuous contraction semigroup on $X$. They preserve constant functions and commute with spatial translations.
\end{lemma}

\begin{proof}
Positivity, \eqref{eq:kernel-semigroup} and the two-sided bound follow from \cite[Section~1, equations~(1.6)--(1.8)]{CabreRoquejoffre2013}. Indeed, $(t^{1/(2s)}+|x|)^m$ is comparable to $t^{m/(2s)}+|x|^m$ with constants depending only on $m$, which gives \eqref{eq:stable-kernel-bounds}.

By positivity and \eqref{eq:kernel-semigroup}, $P_D(t)$ preserves order, preserves constants, and has operator norm at most one on $X$. Translation invariance follows from \eqref{eq:semigroup-definition}. To check strong continuity, fix $f\in X$ and $\varepsilon>0$. Uniform continuity provides $\rho>0$ such that $|f(x-y)-f(x)|\le\varepsilon$ whenever $|y|\le\rho$. Consequently,
\[
 \|P_D(t)f-f\|_\infty
 \le\varepsilon+2\|f\|_\infty
 \int_{|y|>\rho}p_s(Dt,y)\,dy
 \quad\text{for }t>0.
\]
By \eqref{eq:stable-kernel-bounds} the integral over $|y|>\rho$ is $O(Dt\,\rho^{-2s})$. Letting $t\downarrow0$ and then $\varepsilon\downarrow0$ gives strong continuity at zero. For $t,h\ge0$, contraction and \eqref{eq:kernel-semigroup} give $\|P_D(t+h)f-P_D(t)f\|_\infty\le\|P_D(h)f-f\|_\infty$.
\end{proof}

\subsection{Kernel expansion and regularity}
We use $\widehat f(\xi)=\int_{\R^n}e^{-ix\cdot\xi}f(x)\,dx$. The normalisation in \eqref{eq:operator} gives the symbol $|\xi|^\nu$. Indeed, inserting the Gamma integral for $|h|^{-n-\nu}$ into the integral of $1-\cos(h\cdot\xi)$ and integrating the Gaussian in $h$ gives
\[
 \frac{\pi^{n/2}}{\Gamma(n/2+s)}
 \int_0^\infty t^{s-1}(1-e^{-|\xi|^2/(4t)})\,dt
 =c_{n,s}^{-1}|\xi|^{2s}.
\]
The substitution $q=|\xi|^2/(4t)$ for $\xi\ne0$ and integration by parts give the equality. The exact coefficient $c_{n,s}$ will enter the mass integral in \eqref{eq:mass-coeff} through the cancellation in Lemma~\ref{lem:outer-tail}.

\begin{lemma}\label{lem:expansion}
There exists $C_{4}=C_{4}(n,s)>0$ such that for $t>0$ and $|x|\ge t^{1/\nu}$,
\begin{equation}\label{eq:kernel-expansion}
 \left|p_s(t,x)-c_{n,s}t |x|^{-m}\right|
 \le C_{4}t^2 |x|^{-m-\nu}.
\end{equation}
For every integer $k\ge1$ and $0\le\lambda<1$ there is $C_{5}=C_{5}(n,s,k,\lambda)$ such that
\[
 \int_{\R^n}|x|^\lambda|\nabla^k p_s(t,x)|\,dx
 \le C_{5} t^{(\lambda-k)/\nu}\quad\text{for }t>0 .
\]
\end{lemma}
\begin{proof}
By $p_s(t,x)=t^{-n/\nu}p_s(1,t^{-1/\nu}x)$ it suffices to consider $t=1$. Fix $\mu>0$. Let $g$ be supported in $|\xi|\le2$, smooth off zero, and satisfy $|\partial^\gamma g(\xi)|\le C_{6,\gamma}|\xi|^{\mu-|\gamma|}$ for every multi-index $\gamma$ and $\xi\ne0$. Decompose $g$ by a smooth dyadic partition on $|\xi|\asymp2^{-j}$, $j\ge-1$, obtained by subtracting consecutive dilations of a cutoff equal to one near zero. Rescaling to a fixed annulus and integrating by parts $N$ times bounds the inverse transform of the $j$th term by
\[
 C_{7,N}2^{-j(n+\mu)}(1+2^{-j}|x|)^{-N}.
\]
For $|x|\ge1$ and $N>n+\mu$, sum the bounds $C_{7,N}|x|^{-N}2^{j(N-n-\mu)}$ over $2^j\le|x|$ and $C_{7,N}2^{-j(n+\mu)}$ over $2^j>|x|$. Both sums are $O(|x|^{-n-\mu})$.

Choose $\chi_0\in C_c^\infty(B_2)$ equal to one on $B_1$. Apply the dyadic bound with $\mu=2\nu$ to $\chi_0(\xi)(e^{-|\xi|^\nu}-1+|\xi|^\nu)$. The derivative bounds hold because $e^{-q}-1+q$ is $q^2$ times a smooth function of $q$. Testing \eqref{eq:operator} at zero against functions supported away from zero identifies the inverse transform of $|\xi|^\nu$ on $x\ne0$ as $-c_{n,s}|x|^{-m}$. Removing $(1-\chi_0)|\xi|^\nu$ changes the transform by $O(|x|^{-N})$ for any integer $N>n+\nu$, since its derivatives of order $N$ are integrable. The inverse transforms of $\chi_0$ and $(1-\chi_0)e^{-|\xi|^\nu}$ decay rapidly. Combining these terms proves \eqref{eq:kernel-expansion}. For derivatives of order $k$, multiply $\chi_0(e^{-|\xi|^\nu}-1)$ by a monomial of degree $k$ and use $\mu=\nu+k$. Thus $|\nabla^k p_s(1,x)|=O(|x|^{-n-\nu-k})$ at infinity. Fourier inversion bounds the derivatives near zero, so their $|x|^\lambda$ moments are finite for $0\le\lambda<1$.
\end{proof}

\begin{lemma}\label{lem:smooth}
Let $(u,v)$ be a mild solution of \eqref{eq:system} with values in $[0,1]^2$. For each $t_*>0$, all spatial derivatives of $u$ and $v$ are bounded on $[t_*,\infty)\times\R^n$, with bounds depending on the derivative order, $t_*$ and the parameters. The equations hold pointwise for $t>0$.
\end{lemma}
\begin{proof}
Set $[f]_0=\|f\|_\infty$ and $[f]_\lambda=\sup_{x\ne y}|f(x)-f(y)|/|x-y|^\lambda$ for $0<\lambda<1$. Since $\nabla^k p_s(Dt,\cdot)$ has integral zero for $k\ge1$, we can subtract $f(x)$ from $f(x-y)$ in the convolution. For each $k\ge1$, Lemma~\ref{lem:expansion} gives $\|\nabla^k P_D(t)f\|_\infty\le C_{8}t^{(\lambda-k)/\nu}[f]_\lambda$ with $C_{8}=C_{8}(n,s,k,\lambda,D)$. For an increment $h$, the difference $P_D(t)f(x+h)-P_D(t)f(x)$ is bounded in absolute value both by $2[f]_\lambda |h|^\lambda$ and by $C_{8}|h|t^{(\lambda-1)/\nu}[f]_\lambda$ with $k=1$. In the next two bounds $C_{9}$ and $C_{10}$ depend only on $n,s,D,\lambda,\lambda'$. Taking the smaller of the two increment bounds gives
\[
 [P_D(t)f]_{\lambda'}\le C_{9} t^{-(\lambda'-\lambda)/\nu}[f]_\lambda
 \quad\text{for }0\le\lambda<\lambda'<1.
\]
For $k=1$ interpolate the bounds for the first and second derivatives to obtain
$[\nabla P_D(t)f]_{\lambda'}\le C_{10}t^{-(1+\lambda'-\lambda)/\nu}[f]_\lambda$ for $0<\lambda'<1$.

Choose an irrational $\sigma\in(0,\min\{1,\nu\})$. To obtain $k$ spatial derivatives, take an integer $N$ with $N\sigma>k$ and put $\Delta t=t_*/N$. At step $l=1,\ldots,N$, use \eqref{eq:mild} on $[t-\Delta t,t]$ for $t\ge l\Delta t$. Write $(l-1)\sigma=j+\lambda$ with $j$ an integer and $0\le\lambda<1$. The product rule gives the reaction the same $C^{j,\lambda}$ bounds as the solution, starting with boundedness at $l=1$. After $j$ differentiations, use the estimate for $P_D$ with $\lambda'=\lambda+\sigma$ if $\lambda+\sigma<1$, and the estimate for $\nabla P_D$ with $\lambda'=\lambda+\sigma-1$ if $\lambda+\sigma>1$. Irrationality excludes equality. In either case the time singularity is $(t-\tau)^{-\sigma/\nu}$, which is integrable. This gives the bound of order $l\sigma$ and completes the induction.

For $f\in C_b^2(\R^n)$ with uniformly continuous derivatives, \eqref{eq:stable-kernel-bounds} and \eqref{eq:kernel-expansion} give $t^{-1}(P_D(t)f-f)\to-DLf$ in $X$ as $t\downarrow0$. In the symmetric second difference formula the integrand is bounded uniformly in $x$ by a multiple of $\min\{|h|^2,1\}|h|^{-m}$. The higher derivative bounds allow uniform approximation of each spatial derivative by finite differences on $t\ge t_*>0$. Continuity of $(u,v)$ in $X^2$ thus gives continuity of the derivatives there. Taking the time difference quotient in \eqref{eq:mild} now gives \eqref{eq:system} pointwise.
\end{proof}

\subsection{Comparison and compactness}
For a bounded function $h$, let $h_+(x)=\max\{h(x),0\}$. All inequalities between functions are pointwise. We shall use the following scalar comparison argument, including for coefficients obtained by taking differences of nonlinear equations.

\begin{lemma}\label{lem:linear-comparison}\label{lem:comparison}
Let $T,D>0$, and let $A,g$ be bounded measurable functions on $(0,T)\times\R^n$ with $g\le0$. Suppose $z$ is bounded and continuous on $[0,T]\times\R^n$, with $z_0=z(0,\cdot)$, and satisfies the convolution identity
\begin{equation}\label{eq:linear-mild}
 z(t,\cdot)=P_D(t)z_0+
 \int_0^tP_D(t-\tau)
 \bigl[A(\tau,\cdot)z(\tau,\cdot)+g(\tau,\cdot)\bigr]\,d\tau
 \quad\text{for }0\le t\le T.
\end{equation}
If $z_0\le0$, then $z\le0$ on $[0,T]\times\mathbb R^n$.

In particular, scalar mild comparison holds for a reaction that is uniformly Lipschitz in its last variable on the ranges of the two functions being compared.
\end{lemma}

\begin{proof}
Choose $\lambda>\|A\|_\infty$. By Fubini's theorem and the semigroup identity, \eqref{eq:linear-mild} is equivalent to
\begin{equation}\label{eq:shifted-linear}
 \begin{split}
 z(t,\cdot)&=e^{-\lambda t}P_D(t)z_0\\
 &\quad+\int_0^te^{-\lambda(t-\tau)}P_D(t-\tau)
 \bigl[(A(\tau,\cdot)+\lambda)z(\tau,\cdot)+g(\tau,\cdot)\bigr]\,d\tau
 \end{split}
 \quad\text{for }0\le t\le T.
\end{equation}
The coefficient $A+\lambda$ is nonnegative and bounded by $2\lambda$. Applying positivity of $P_D(t)$ to \eqref{eq:shifted-linear} therefore gives
\[
 \|z_+(t,\cdot)\|_\infty
 \le2\lambda\int_0^t\|z_+(\tau,\cdot)\|_\infty\,d\tau
 \quad\text{for }0\le t\le T.
\]
Gronwall's inequality proves $z\le0$.

For two scalar equations with the same reaction $f(t,x,\zeta)$, take their difference and write
\[
 f(t,x,z_1)-f(t,x,z_2)=A(t,x)(z_1-z_2).
\]
Set $A=0$ where $z_1=z_2$. Elsewhere the uniform Lipschitz constant of $f$ bounds the absolute value of the divided difference. When the first source is at most the second, their difference is $g\le0$ in \eqref{eq:linear-mild} for $z=z_1-z_2$. Hence $z_1(0,\cdot)\le z_2(0,\cdot)$ implies $z_1\le z_2$. For a differentiable comparison function in the generator domain, variation of constants gives the source as $\partial_t z_i+DLz_i-f(t,x,z_i)$.
\end{proof}

\begin{lemma}\label{lem:wellposedness}
For every $(u_0,v_0)\in X^2$ with $0\le u_0,v_0\le1$, system \eqref{eq:system} has a unique global mild solution $(u,v)\in C([0,\infty);X^2)$ with these initial values. The solution satisfies $0\le u,v\le1$.
\end{lemma}

\begin{proof}
In this proof and in Lemma~\ref{lem:compactness}, $F=(F_1,F_2)$ denotes the reaction in the original variables $(u,v)$,
\begin{equation}\label{eq:reaction-definition}
 F_1(\alpha,\beta)=r\alpha(1-\alpha-a\beta),
 \qquad
 F_2(\alpha,\beta)=\beta(1-\beta-b\alpha)
 \quad\text{for }(\alpha,\beta)\in[0,1]^2.
\end{equation}
Choose $\lambda=\max\{ra,r,b,1\}$ and set $G_i(\alpha,\beta)=F_i(\alpha,\beta)+\lambda z_i$, where $z_1=\alpha$ and $z_2=\beta$. For $0\le\alpha,\beta\le1$,
\[
 0\le G_1(\alpha,\beta)
 \le\alpha\bigl[\lambda+r(1-\alpha)\bigr]\le\lambda.
\]
Indeed, the lower inequality follows from $\lambda\ge ra$, and the last inequality follows from
\[
 \lambda-\alpha\bigl[\lambda+r(1-\alpha)\bigr]
 =(1-\alpha)(\lambda-r\alpha)\ge0.
\]
For the second component, $\lambda\ge b$ and $\lambda\ge1$ give $0\le G_2(\alpha,\beta)\le\beta(\lambda+1-\beta)\le\lambda$, since $(1-\beta)(\lambda-\beta)\ge0$.

For $T>0$, consider pairs $\mathbf z=(z_1,z_2)\in C([0,T];X^2)$ with values in $[0,1]^2$. Put $(z_{1,0},z_{2,0})=(u_0,v_0)$ and define $\mathcal T=(\mathcal T_1,\mathcal T_2)$ by
\begin{equation}\label{eq:nonlinear-shift}
 \begin{split}
 \mathcal T_i\mathbf z(t,\cdot)
 &=e^{-\lambda t}P_{D_i}(t)z_{i,0}\\
 &\quad+\int_0^te^{-\lambda(t-\tau)}P_{D_i}(t-\tau)
 G_i\bigl(\mathbf z(\tau,\cdot)\bigr)\,d\tau
 \end{split}
 \quad\text{for }0\le t\le T,\ i\in\{1,2\},
\end{equation}
where $G=(G_1,G_2)$ is the shifted reaction. By Lemma~\ref{lem:semigroup} and $0\le G_i\le\lambda$, each component of $\mathcal T\mathbf z$ lies between zero and
\[
 e^{-\lambda t}+\lambda\int_0^te^{-\lambda(t-\tau)}\,d\tau=1.
\]
Thus $\mathcal T$ preserves this closed subset of $C([0,T];X^2)$. Since $G$ is Lipschitz on the square, there is $C_{11}>0$, depending only on $r,a,b$, such that
\[
 \|\mathcal T\mathbf z-\mathcal T\widetilde{\mathbf z}\|_{C([0,T];X^2)}
 \le C_{11}T
 \|\mathbf z-\widetilde{\mathbf z}\|_{C([0,T];X^2)}.
\]
If $C_{11}T<1$, the contraction theorem gives a unique fixed point of $\mathcal T$. Undoing the exponential shift as in Lemma~\ref{lem:linear-comparison} gives \eqref{eq:mild}. Since $C_{11}$ is independent of the initial pair in $[0,1]^2$, the same time step extends the solution to all $t\ge0$.

For any two mild solutions with the same initial data, let $d_0(t)$ be their distance in $X^2$. On each finite time interval the polynomial reaction has a Lipschitz constant $K$ on a bounded set containing both ranges. By \eqref{eq:mild}, $d_0(t)\le K\int_0^t d_0(\tau)\,d\tau$, so Gronwall's inequality yields uniqueness. Lemma~\ref{lem:semigroup} gives continuity in $X^2$ at $t=0$.
\end{proof}

For two pairs of densities write $(u_1,v_1)\preceq(u_2,v_2)$ if $u_1\le u_2$ and $v_1\ge v_2$.

\begin{lemma}\label{lem:competitive-comparison}
For $j=1,2$, let $(u_j,v_j)$ solve \eqref{eq:system} with initial data $(u_{j,0},v_{j,0})$ as in Lemma~\ref{lem:wellposedness}. If $(u_{1,0},v_{1,0})\preceq(u_{2,0},v_{2,0})$, then
\[
 (u_1(t,\cdot),v_1(t,\cdot))
 \preceq(u_2(t,\cdot),v_2(t,\cdot))
 \quad\text{for }t\ge0.
\]
\end{lemma}

\begin{proof}
For $j=1,2$ put $w_j=1-v_j$ and $\mathbf z_j=(z_{j,1},z_{j,2})=(u_j,w_j)$. Here $j$ indexes solutions. Since $P_1(t)$ preserves constants, the reaction $H=(H_1,H_2)$ for either $\mathbf z_j$ is
\begin{equation}\label{eq:cooperative-reaction}
 H_1(\alpha,\gamma)=r\alpha(1-a-\alpha+a\gamma),
 \qquad
 H_2(\alpha,\gamma)=(1-\gamma)(b\alpha-\gamma)
 \quad\text{for }(\alpha,\gamma)\in[0,1]^2.
\end{equation}
The off-diagonal derivatives satisfy
\[
 \partial_\gamma H_1=ra\alpha\ge0,
 \qquad
 \partial_\alpha H_2=b(1-\gamma)\ge0
 \quad\text{on }[0,1]^2.
\]
Moreover, $H(\mathbf z)+\lambda\mathbf z$ is coordinatewise nondecreasing on the square whenever $\lambda\ge\max\{r(a+1),b+1\}$.

Subtract the shifted mild formulas for $\mathbf z_1$ and $\mathbf z_2$. The initial contribution is nonpositive. Replacing $\mathbf z_1$ in $H(\mathbf z_1)+\lambda\mathbf z_1$ by $\max\{\mathbf z_1,\mathbf z_2\}$ componentwise increases or preserves each component. Lipschitz continuity of the shifted reaction and positivity and contraction of $P_{D_i}$ give $C_{12}>0$ such that
\[
 \sum_{i=1}^2\|(z_{1,i}-z_{2,i})_+(t,\cdot)\|_\infty
 \le C_{12}\int_0^t
 \sum_{i=1}^2\|(z_{1,i}-z_{2,i})_+(\tau,\cdot)\|_\infty\,d\tau,
\]
for $t\ge0$. By Gronwall's inequality the two positive parts vanish. Thus $u_1\le u_2$ and $1-v_1\le1-v_2$, as required.
\end{proof}

\begin{lemma}\label{lem:heat-bounds}
The solution from Lemma~\ref{lem:wellposedness} satisfies
\begin{equation}\label{eq:linear-bounds}
 \begin{split}
 e^{-ra t}P_d(t)u_0(x)&\le u(t,x)\le e^{rt}P_d(t)u_0(x),\\
 e^{-b t}P_1(t)v_0(x)&\le v(t,x)\le e^tP_1(t)v_0(x)
 \end{split}
 \quad\text{for }t\ge0,\ x\in\mathbb R^n.
\end{equation}
Each component is strictly positive at every positive time if its initial value is nonzero. If $u_0$ is compactly supported and nonzero, then, for each fixed $t>0$, there are positive constants $C_{13}(t)$ and $C_{14}(t)$ such that
\begin{equation}\label{eq:fixed-time-u-tails}
 C_{13}(t)(1+|x|)^{-m}
 \le u(t,x)\le C_{14}(t)(1+|x|)^{-m}
 \quad\text{for }x\in\mathbb R^n.
\end{equation}
In particular, at time one the constants can be fixed so that
\begin{equation}\label{eq:tails}
 C_{13}(1)(1+|x|)^{-m}
 \le u(1,x)\le C_{14}(1)(1+|x|)^{-m}
 \quad\text{for }x\in\mathbb R^n.
\end{equation}
If $v_0$ is nonzero and compactly supported, \eqref{eq:fixed-time-u-tails} holds with $u,C_{13}(t),C_{14}(t)$ replaced by $v,C_{15}(t),C_{16}(t)$, respectively.
\end{lemma}

\begin{proof}
Since $0\le u,v\le1$, the first equation satisfies
\[
 -ra u\le r u(1-u-av)\le r u
 \quad\text{for }t\ge0,\ x\in\mathbb R^n.
\]
Lemma~\ref{lem:linear-comparison} with linear reactions $-ra u$ and $ru$ gives the bounds for $u$ in \eqref{eq:linear-bounds}. The inequalities $-bv\le v(1-v-bu)\le v$ give the bounds for $v$. If a component has nonzero initial data, its lower bound is strictly positive for $t>0$ by positivity of $p_s$.

Suppose that $\operatorname{supp}u_0\subset B_R$ for some $R>0$. Since $u_0\ge0$ is continuous and nonzero, its integral is positive. The lower bound in \eqref{eq:stable-kernel-bounds}, together with $|x-y|\le|x|+R$ for $y\in B_R$, gives
\[
 P_d(t)u_0(x)
 \ge C_{3}^{-1}\frac{dt\,\|u_0\|_{L^1(\mathbb R^n)}}
 {\bigl((dt)^{1/(2s)}+|x|+R\bigr)^m}
 \quad\text{for }x\in\mathbb R^n.
\]
For fixed $t>0$, the right-hand side is bounded below by a positive multiple of $(1+|x|)^{-m}$. The upper kernel bound gives the corresponding upper estimate when $|x|\ge2R+1$, because $|x-y|\ge|x|/2$ there. On the remaining bounded set, the contraction estimate $P_d(t)u_0\le\|u_0\|_\infty$ supplies an upper multiple of the same weight. Combining these estimates with \eqref{eq:linear-bounds} proves \eqref{eq:fixed-time-u-tails}. The argument for $v$ is identical, with $d$ replaced by one.
\end{proof}

\begin{lemma}\label{lem:compactness}
Let $(u,v)$ be the solution from Lemma~\ref{lem:wellposedness}. For every sequence $t_j\to\infty$ and every sequence $x_j\in\mathbb R^n$, a subsequence of
\[
 \bigl(u(t_j+t,x_j+x),v(t_j+t,x_j+x)\bigr)
\]
converges locally uniformly on $\mathbb R\times\mathbb R^n$ to a bounded entire mild solution of \eqref{eq:system}. The limit takes values in $[0,1]^2$ and belongs to $C(\mathbb R;X^2)$.
\end{lemma}

\begin{proof}
Put $\mathbf U=(U_1,U_2)=(u,v)$ and let $F$ be as in \eqref{eq:reaction-definition}. Since $\mathbf U$ takes values in $[0,1]^2$, we have $|F_i(\mathbf U)|\le C_{17}$ for $i=1,2$, with $C_{17}$ depending only on $r,a,b$. Applying \eqref{eq:mild} on $[t-1/2,t]$ gives
\begin{equation}\label{eq:compactness-mild-window}
 U_i(t,\cdot)=P_{D_i}(1/2)U_i(t-1/2,\cdot)
 +\int_0^{1/2}P_{D_i}(\tau)
 F_i(\mathbf U(t-\tau,\cdot))\,d\tau
 \quad\text{for }t\ge1.
\end{equation}
For $\rho\ge0$, define
\[
 \begin{split}
 \omega_0(\rho)=\max_{i\in\{1,2\}}\sup_{|h|\le\rho}
 \biggl(&\|p_s(D_i/2,\cdot+h)-p_s(D_i/2,\cdot)\|_1\\
 &+C_{17}\int_0^{1/2}
 \|p_s(D_i\tau,\cdot+h)-p_s(D_i\tau,\cdot)\|_1\,d\tau\biggr).
 \end{split}
\]
For each $\tau>0$, translation continuity in $L^1$ gives $\sup_{|h|\le\rho}\|p_s(D_i\tau,\cdot+h)-p_s(D_i\tau,\cdot)\|_1\to0$ as $\rho\downarrow0$. This supremum is at most two. Bounding the time integral by the integral of the supremum and applying dominated convergence gives $\omega_0(\rho)\to0$. By \eqref{eq:compactness-mild-window},
\begin{equation}\label{eq:spatial-modulus}
 |U_i(t,x+h)-U_i(t,x)|\le\omega_0(|h|)
 \quad\text{for }t\ge1,\ x,h\in\mathbb R^n,\ i\in\{1,2\}.
\end{equation}
The function $\omega_0$ is bounded because the kernels have mass one.

For $\eta>0$, the mild formula starting at $t$ gives
\begin{equation}\label{eq:temporal-modulus}
 \|U_i(t+\eta,\cdot)-U_i(t,\cdot)\|_\infty
 \le\int_{\mathbb R^n}p_s(D_i\eta,y)\omega_0(|y|)\,dy
 +C_{17}\eta
 \quad\text{for }t\ge1,\ i\in\{1,2\}.
\end{equation}
Since $\omega_0$ is bounded and tends to zero at zero, Lemma~\ref{lem:semigroup} shows that the right side of \eqref{eq:temporal-modulus} tends to zero as $\eta\downarrow0$, uniformly in $t\ge1$ and $i=1,2$.

Write $\mathbf U_j(t,x)=(U_{j,1},U_{j,2})(t,x)=\mathbf U(t_j+t,x_j+x)$ for $t\ge-t_j$. On every compact subset of $\R\times\R^n$, \eqref{eq:spatial-modulus} and \eqref{eq:temporal-modulus} apply to $\mathbf U_j$ for large $j$, since $t_j+t\ge1$ there. As $0\le U_{j,i}\le1$, Arzel\`a--Ascoli and a diagonal extraction give a subsequence converging locally uniformly to $\mathbf U^*=(U_1^*,U_2^*)$. The two moduli pass to the limit at every pair of points. Taking the spatial supremum in the resulting time estimate gives $\mathbf U^*\in C(\R;X^2)$.

It remains to verify the mild equation. Fix real numbers $\alpha<t$ and a point $x\in\mathbb R^n$. For sufficiently large $j$, the translated solution satisfies the mild formula on $[\alpha,t]$. In its initial term, local uniform convergence and the integrability of $p_s(D_i(t-\alpha),\cdot)$ give
\[
 P_{D_i}(t-\alpha)U_{j,i}(\alpha,\cdot)(x)
 \to P_{D_i}(t-\alpha)U_i^*(\alpha,\cdot)(x).
\]
For $\alpha<\tau<t$ and $y\in\R^n$ the integrand $p_s(D_i(t-\tau),y)F_i(\mathbf U_j(\tau,x-y))$ converges pointwise. Its absolute value is at most $C_{17}p_s(D_i(t-\tau),y)$, whose integral in $(\tau,y)$ is $C_{17}(t-\alpha)$. Dominated convergence gives
\begin{equation}\label{eq:entire-mild}
 U_i^*(t,\cdot)=P_{D_i}(t-\alpha)U_i^*(\alpha,\cdot)
 +\int_\alpha^tP_{D_i}(t-\tau)
 F_i(\mathbf U^*(\tau,\cdot))\,d\tau
 \quad\text{for }\alpha<t,\ i\in\{1,2\}.
\end{equation}
Since $\alpha$ was arbitrary, \eqref{eq:entire-mild} proves that the limit is an entire mild solution.
\end{proof}

For the one-dimensional wave argument, we also use bounded continuous profiles with the topology of uniform convergence on compact intervals. Define
\[
 \mathcal C=\{\varphi\in C(\mathbb R;\mathbb R^2):
                  \varphi(x)\in[0,1]^2\text{ for }x\in\mathbb R\}.
\]
For $\varphi=(\varphi_1,\varphi_2)\in\mathcal C$ put $Q_t\varphi=(u(t,\cdot),1-v(t,\cdot))$, with $(u_0,v_0)=(\varphi_1,1-\varphi_2)$. Here we interpret \eqref{eq:mild} pointwise by convolution and require convergence to the initial data uniformly on compact intervals as $t\downarrow0$. The reaction in the variables of $Q_t$ is \eqref{eq:cooperative-reaction}.

\begin{lemma}\label{lem:compact-open-flow}
The maps $Q_t$ are defined on $\mathcal C$ for $t\ge0$ and form a semiflow. The map $(t,\varphi)\mapsto Q_t\varphi$ is jointly continuous in the compact-open topology. For every fixed $t>0$, the set $Q_t\mathcal C$ has compact closure in $\mathcal C$. Each $Q_t$ preserves componentwise order and commutes with spatial translations.
\end{lemma}

\begin{proof}
Apply \eqref{eq:nonlinear-shift} on the complete space of continuous maps from $[0,T]\times\R$ to $[0,1]^2$ with the supremum distance. For a bounded continuous initial profile the heat convolution is jointly continuous for $t>0$ and converges to the profile uniformly on each compact interval as $t\downarrow0$. Indeed, use uniform continuity on a larger interval and \eqref{eq:stable-kernel-bounds} for its complement. The integral term is continuous by dominated convergence and is bounded in norm by $\lambda t$. Thus for $C_{11}T<1$ the contraction in Lemma~\ref{lem:wellposedness} gives a unique solution on $[0,T]$. Iteration and uniqueness yield $Q_{t+h}=Q_tQ_h$ for $t,h\ge0$.

To check continuity with respect to a profile, let $\varphi_j\to\varphi$ locally uniformly, with all profiles in $\mathcal C$. On any fixed interval $0\le t\le T$, \eqref{eq:stable-kernel-bounds} gives a uniform estimate
\[
 \sup_{0<t\le T}\int_{|y|>R}p_s(Dt,y)\,dy
 \le C_{18}DT R^{-2s}
 \quad\text{for }R\ge(DT)^{1/(2s)},\ D\in\{d,1\},
\]
where $C_{18}$ depends only on $s$. Splitting each convolution into a bounded spatial region and its complement therefore proves that
\[
 P_D(t)\varphi_j\to P_D(t)\varphi
 \quad\text{locally uniformly for }(t,x)\in[0,T]\times\mathbb R.
\]
The bound for $|y|>R$ also applies to the integral in \eqref{eq:nonlinear-shift} with uniformly bounded integrands. On $|y|\le R$, local uniform convergence of the integrands suffices. Hence each fixed Picard iterate depends continuously on $\varphi$ for local uniform convergence. For $C_{11}T<1$ the error after $k$ iterates is bounded in the global supremum norm by $(C_{11}T)^k/(1-C_{11}T)$, independently of the initial profile. Letting $j\to\infty$ first and then $k\to\infty$ gives local uniform convergence of the solutions on $[0,T]\times\R$. Iterating over intervals of length $T$ gives joint continuity for all $t\ge0$.

Fix $t>0$. Using $[t/2,t]$ in the proof of \eqref{eq:spatial-modulus} gives a common spatial modulus for all $Q_t\varphi$, $\varphi\in\mathcal C$. Their values lie in $[0,1]^2$, so Arzel\`a--Ascoli on $[-j,j]$, $j\in\N$, and a diagonal extraction give compact closure in $\mathcal C$. The positive-part estimate in the proof of Lemma~\ref{lem:competitive-comparison} uses only the pointwise convolution formula and boundedness, and thus gives order preservation on $\mathcal C$. Translation invariance of $P_D$ and uniqueness give the commutation with spatial translations.
\end{proof}

\subsection{Scalar estimates}\label{sec:scalar-estimates}

The following scalar bounds will be used for both species. The constants may depend on the parameters and initial functions.

Define
\begin{equation}\label{eq:algebraic-profile}
 \phi(x)=\frac{1}{1+|x|^m}
 \text{ for }x\in\mathbb R^n,
 \qquad
 \phi_R(x)=\phi(x/R)
 \text{ for }R>0,\ x\in\mathbb R^n.
\end{equation}
Write $\mathcal D(L)$ for the domain of the generator $-L$ of $P_1$ on $X$.

\begin{lemma}\label{lem:profile}
The function $\phi$ belongs to $\mathcal D(L)$. There exists a constant
$C_{19}>0$, depending only on $n$ and $s$, such that
\begin{equation}\label{eq:profile-generator-bound}
 |L\phi(x)|\le C_{19}\phi(x)
 \text{ for }x\in\mathbb R^n.
\end{equation}
Consequently,
\begin{equation}\label{eq:scaled-profile-generator-bound}
 |L\phi_R(x)|\le C_{19}R^{-2s}\phi_R(x)
 \text{ for }R>0,\ x\in\mathbb R^n.
\end{equation}
\end{lemma}

\begin{proof}
Since $m>n$, the function $\phi$ is integrable. If $m<2$, then $n=1$
and $2s<1$. In this case, $\phi$ is globally Lipschitz, and the part of
the singular integral over $|h|<1$ is bounded in absolute value by a
constant times $\int_0^1 r^{-2s}\,dr$. If $m\ge2$, then
$\phi\in C_b^2(\mathbb R^n)$, and we use the absolutely convergent
identity
\begin{equation}\label{eq:profile-symmetric-integral}
 L\phi(x)=\frac{c_{n,s}}2
 \int_{\mathbb R^n}
 \frac{2\phi(x)-\phi(x+h)-\phi(x-h)}{|h|^m}\,dh
 \text{ for }x\in\mathbb R^n.
\end{equation}
For $m\ge2$, Taylor's formula bounds the numerator in \eqref{eq:profile-symmetric-integral} by $\|D^2\phi\|_\infty|h|^2$ for $|h|<1$. For both ranges of $m$, the integral on $|h|\ge1$ is bounded since $\phi$ is bounded and $m>n$. Hence there exists $C_{20}>0$, depending only on $n,s$, such that
\begin{equation}\label{eq:profile-compact-bound}
 |L\phi(x)|\le C_{20}
 \text{ for }|x|\le2.
\end{equation}

In the following estimates for $\phi$ only, write $r=|x|$. For $r\ge2$ we use the bound obtained by differentiating \eqref{eq:algebraic-profile},
\begin{equation}\label{eq:profile-hessian-bound}
 |D^2\phi(y)|\le C_{21}|y|^{-m-2}
 \text{ for }|y|\ge1,
\end{equation}
where $C_{21}>0$ depends only on $n,s$. Even when $m<2$, the function
$\phi$ is smooth near every point of the segment
$\{x+\vartheta h:-1\le\vartheta\le1\}$ whenever $|h|\le r/2$.
Thus \eqref{eq:profile-hessian-bound} and the second-difference formula
give
\begin{equation}\label{eq:profile-near-bound}
 \left|\frac{c_{n,s}}2\int_{|h|\le r/2}
 \frac{2\phi(x)-\phi(x+h)-\phi(x-h)}{|h|^m}\,dh\right|
 \le C_{22}r^{-m-2s}
 \text{ for }r=|x|\ge2,
\end{equation}
where $C_{22}>0$ depends only on $n,s$. Indeed, along the segment $|x+\vartheta h|\ge r/2$. The bound $O(r^{-m-2})$ for the Hessian is multiplied by $\int_0^{r/2}\ell^{1-2s}\,d\ell=O(r^{2-2s})$, giving the power in \eqref{eq:profile-near-bound}.

On $|h|>r/2$, the terms containing $\phi(x)$ are bounded by
\[
 c_{n,s}\phi(x)\int_{|h|>r/2}|h|^{-m}\,dh
 =\frac{c_{n,s}|\mathbb S^{n-1}|}{2s}
   \phi(x)(r/2)^{-2s}
 \text{ for }r=|x|\ge2.
\]
For either translated term, we have
\[
 \int_{|h|>r/2}\frac{\phi(x\pm h)}{|h|^m}\,dh
 \le (2/r)^m\|\phi\|_{L^1(\mathbb R^n)}
 \text{ for }r=|x|\ge2.
\]
Together with \eqref{eq:profile-near-bound}, these estimates bound
$|L\phi(x)|$ by a fixed multiple of $r^{-m}$. Since
$r^{-m}\le2\phi(x)$ for $r\ge2$, and since $\phi$ has a positive
minimum on $\overline B_2$, equation~\eqref{eq:profile-compact-bound}
proves \eqref{eq:profile-generator-bound} after $C_{19}$ is fixed.

To prove $\phi\in\mathcal D(L)$, truncate the symmetric integral to $|h|\ge\varepsilon$. The truncation error is $O(\varepsilon^{1-2s})$ for $m<2$ by the Lipschitz bound, and $O(\varepsilon^{2-2s})$ for $m\ge2$ by Taylor's formula, uniformly in $x$. Each truncated integral is uniformly continuous by integrability of the truncated kernel and uniform continuity of $\phi$. Thus $L\phi\in X$.

Let $\zeta_\varepsilon$ be a nonnegative smooth mollifier with integral
one and support in $B_\varepsilon$. Uniform continuity gives
$\zeta_\varepsilon*\phi\to\phi$ and
$\zeta_\varepsilon*(L\phi)\to L\phi$ uniformly. The uniform estimates
near the singularity justify Fubini's theorem after symmetric
truncation, and hence
$L(\zeta_\varepsilon*\phi)=\zeta_\varepsilon*(L\phi)$.
The smooth convolutions belong to the generator domain by the symmetric difference argument in Lemma~\ref{lem:smooth}. Since $L$ is closed, $\phi\in\mathcal D(L)$. Finally,
the change of variables $h=Rz$ in the singular integral gives
$L\phi_R(x)=R^{-2s}(L\phi)(x/R)$, and
\eqref{eq:scaled-profile-generator-bound} follows from
\eqref{eq:profile-generator-bound}.
\end{proof}

Let $D,\varrho,\kappa>0$. For a nonnegative function
$w_0\in\mathrm{BUC}(\mathbb R^n)$, consider
\begin{equation}\label{eq:scalar-logistic-problem}
 \begin{cases}
  w_t+DLw=\varrho w-\kappa w^2
       &\text{ for }t>0,\ x\in\mathbb R^n,\\
  w(0,x)=w_0(x)
       &\text{ for }x\in\mathbb R^n.
 \end{cases}
\end{equation}
We use the mild formulation $w(t,\cdot)=P_D(t)w_0+\int_0^tP_D(t-\tau)(\varrho w-\kappa w^2)(\tau,\cdot)\,d\tau$. The reaction is locally Lipschitz, so the contraction argument of Lemma~\ref{lem:wellposedness} gives a unique local solution. Put $M=\max\{\|w_0\|_\infty,\varrho/\kappa\}$. Lemma~\ref{lem:linear-comparison} with the constant subsolution $0$ and supersolution $M$ gives $0\le w\le M$, allowing continuation for all $t\ge0$.

\begin{lemma}\label{lem:sharpupper}
Let $w_0\in X$ be nonnegative with compact support. The solution $w$ of \eqref{eq:scalar-logistic-problem} satisfies
\begin{equation}\label{eq:sharp-scalar-upper}
 w(t,x)\le C_{23}\min\left\{1,
       \frac{e^{\varrho t}}{1+|x|^m}\right\}
 \text{ for }t\ge0,\ x\in\mathbb R^n,
\end{equation}
where $C_{23}>0$ depends only on $n,s,D,\varrho,\kappa,w_0$.
For every $\theta>0$, it follows that
\begin{equation}\label{eq:scalar-level-upper}
 w(t,x)\ge\theta
 \quad\Longrightarrow\quad
 |x|\le(C_{23}/\theta)^{1/m}e^{\varrho t/m}
 \text{ for }t\ge0,\ x\in\mathbb R^n.
\end{equation}
\end{lemma}

\begin{proof}
Fix $R_*>0$ in terms of $w_0$ so that $\supp w_0\subset B_{R_*}$, for example the least positive integer with this property. Take $R_0=1$ and let $A_0$ be the smallest number satisfying
\[
 A_0\ge\max\left\{\frac\varrho\kappa,
       \|w_0\|_\infty\bigl(1+(R_*/R_0)^m\bigr)\right\}.
\]
For $t\ge0$, define
\begin{equation}\label{eq:sharp-upper-parameters}
 \begin{split}
 R(t)&=R_0e^{\varrho t/m},\\
 A(t)&=A_0\exp\left\{
  \frac{DC_{19}m}{2s\varrho}R_0^{-2s}
  \bigl(1-e^{-2s\varrho t/m}\bigr)\right\},\\
 W(t,x)&=A(t)\phi(x/R(t))
       \text{ for }x\in\mathbb R^n.
 \end{split}
\end{equation}
The choice of $A_0$ gives $W(0,\cdot)\ge w_0$. By
\eqref{eq:algebraic-profile} and differentiation in time,
\[
 \frac{W_t(t,x)}{W(t,x)}
 =\frac{A'(t)}{A(t)}+\varrho\bigl(1-\phi(x/R(t))\bigr)
 \text{ for }t\ge0,\ x\in\mathbb R^n.
\]
Since $A'/A=DC_{19}R^{-2s}$ and $A\ge\varrho/\kappa$,
\eqref{eq:scaled-profile-generator-bound} yields
\begin{equation}\label{eq:sharp-upper-residual}
 \begin{split}
 W_t+DLW-\varrho W+\kappa W^2
 &\ge W\left\{
   \frac{A'}A-DC_{19}R^{-2s}
   +(\kappa A-\varrho)\phi(x/R)\right\}\\
 &\ge0
 \text{ for }t>0,\ x\in\mathbb R^n.
 \end{split}
\end{equation}
By Lemma~\ref{lem:profile}, $W(\tau,\cdot)\in\mathcal D(L)$ for each $\tau\ge0$. Integrating the derivative of $P_D(t-\tau)W(\tau,\cdot)$ over $0\le\tau\le t$ and using \eqref{eq:sharp-upper-residual} gives the mild supersolution inequality for $W$. Since $w_0\le W(0,\cdot)$, Lemma~\ref{lem:linear-comparison} yields $w\le W$.

The function $A$ is bounded above by
$A_\infty=A_0\exp(DC_{19}mR_0^{-2s}/(2s\varrho))$. Thus
\[
 w(t,x)\le
 \frac{A_\infty R_0^m e^{\varrho t}}
      {R_0^m e^{\varrho t}+|x|^m}
 \le\frac{A_\infty R_0^m e^{\varrho t}}{1+|x|^m}
 \text{ for }t\ge0,\ x\in\mathbb R^n.
\]
Combining this inequality with $w\le M$ proves
\eqref{eq:sharp-scalar-upper} with
$C_{23}=\max\{M,A_\infty R_0^m\}$. Finally,
\eqref{eq:scalar-level-upper} follows by solving the second bound in
\eqref{eq:sharp-scalar-upper} for $|x|^m$.
\end{proof}

Fix the smooth function
\begin{equation}\label{eq:compact-profile}
 \psi(x)=
 \begin{cases}
  \displaystyle\exp\left(1-\frac1{1-|x|^2}\right)
       &\text{ for }|x|<1,\\
  0    &\text{ for }|x|\ge1.
 \end{cases}
\end{equation}
In particular, $\psi\in C_c^\infty(\mathbb R^n)$,
$0\le\psi\le1$, and $\psi(0)=1$. For $R>0$ and
$x_0\in\mathbb R^n$, define
$\psi_{R,x_0}(x)=\psi((x-x_0)/R)$.

\begin{lemma}\label{lem:bump}
There exists $\Lambda>0$, depending only on $n,s$, such that
\begin{equation}\label{eq:compact-profile-bound}
 L\psi_{R,x_0}(x)\le\Lambda R^{-2s}\psi_{R,x_0}(x)
 \text{ for }R>0,\ x_0,x\in\mathbb R^n.
\end{equation}
If $g=\varrho-D\Lambda R^{-2s}>0$ and a positive function $h$ satisfies
$h'=gh-\kappa h^2$, then $h(t)\psi_{R,x_0}(x)$ is a subsolution
of the equation in \eqref{eq:scalar-logistic-problem} on the interval
where $h$ is defined.
\end{lemma}

\begin{proof}
The smoothness and compact support of $\psi$ imply that $L\psi$ is
bounded and continuous. At every $x\in\partial B_1$, the singular
integral is absolutely convergent and gives
\[
 L\psi(x)=-c_{n,s}\int_{B_1}
       \frac{\psi(y)}{|x-y|^m}\,dy<0
 \text{ for }x\in\partial B_1.
\]
By continuity and compactness there is $\delta\in(0,1)$ such that $L\psi<0$ for $1-\delta<|x|<1+\delta$. On $\overline B_{1-\delta}$ the positive minimum of $\psi$ bounds $L\psi/\psi$ from above, and for $|x|>1$ the integral gives $L\psi<0$. Hence $L\psi\le\Lambda\psi$ on $\R^n$ for some $\Lambda>0$. Translation and scaling give \eqref{eq:compact-profile-bound}.

For $Z(t,x)=h(t)\psi_{R,x_0}(x)$,
\eqref{eq:compact-profile-bound} and the equation for $h$ yield
\[
 Z_t+DLZ
 \le(\varrho h-\kappa h^2)\psi_{R,x_0}
 \le\varrho Z-\kappa Z^2
\]
for all $x\in\R^n$ and every $t$ in the interval of existence of $h$. The second inequality follows from $\psi_{R,x_0}^2\le\psi_{R,x_0}$.
\end{proof}

For a solution $w$ of \eqref{eq:scalar-logistic-problem} and
$\theta>0$, define
\begin{equation}\label{eq:scalar-superlevel-set}
 E_\theta^w(t)=\{x\in\mathbb R^n:w(t,x)\ge\theta\}
 \text{ for }t\ge0.
\end{equation}

\begin{lemma}\label{lem:scalar}
Suppose that $w_0\in\mathrm{BUC}(\mathbb R^n)$ is nonnegative,
nonzero, and compactly supported. Then
\begin{equation}\label{eq:scalar-interior-convergence}
 \lim_{t\to\infty}
 \sup_{|x|\le e^{\sigma t}}
 \left|w(t,x)-\frac\varrho\kappa\right|=0
 \text{ for every }0<\sigma<\frac\varrho m,
\end{equation}
and
\begin{equation}\label{eq:scalar-exterior-convergence}
 \lim_{t\to\infty}\sup_{|x|\ge e^{\sigma t}}w(t,x)=0
 \text{ for every }\sigma>\frac\varrho m.
\end{equation}
In fact $w(t_j,x_j)\to\varrho/\kappa$ whenever $t_j\to\infty$ and $|x_j|=o(e^{\varrho t_j/m})$. For every $\theta\in(0,\varrho/\kappa)$, there exist
$b_\theta,B_\theta,T_\theta>0$ such that
\begin{equation}\label{eq:scalar-critical-level-bounds}
 B_{b_\theta e^{\varrho t/m}}
 \subseteq E_\theta^w(t)
 \subseteq\overline B_{B_\theta e^{\varrho t/m}}
 \text{ for }t\ge T_\theta.
\end{equation}
\end{lemma}

\begin{proof}
Let $M=\max\{\|w_0\|_\infty,\varrho/\kappa\}$. On $[0,M]$,
$\varrho z-\kappa z^2\ge(\varrho-\kappa M)z$, so scalar comparison gives
\begin{equation}\label{eq:scalar-positive-time-lower}
 w(1,x)\ge e^{\varrho-\kappa M}P_D(1)w_0(x)
 \ge\frac{\eta_0}{1+|x|^m}
 \text{ for }x\in\mathbb R^n,
\end{equation}
for some $\eta_0>0$. To verify the second inequality, choose $R_*>0$
with $\operatorname{supp}w_0\subset B_{R_*}$ and use
\[
 1+|x-y|^m\le
 \bigl[1+2^{m-1}(1+R_*^m)\bigr](1+|x|^m)
 \text{ for }x\in\mathbb R^n,\ y\in B_{R_*}.
\]
The lower kernel estimate \eqref{eq:stable-kernel-bounds}, integrated against $w_0$,
then gives a positive value of $\eta_0$ because $\int w_0>0$.

The upper inclusion in \eqref{eq:scalar-critical-level-bounds} follows from
\eqref{eq:scalar-level-upper}, with
$B_\theta=(C_{23}/\theta)^{1/m}$. In the rest of this proof $b>0$ denotes a free radius factor. For a terminal time $T>1$, put
\begin{equation}\label{eq:scalar-terminal-bump-parameters}
 R_T=T^{1/s},
 \qquad
 g_T=\varrho-D\Lambda R_T^{-2s},
 \qquad
 a_T=\frac{\eta_0}
 {1+(b e^{\varrho T/m}+R_T)^m}.
\end{equation}
For large $T$ we have $g_T>0$. If $|x_0|\le b e^{\varrho T/m}$, then $|x|\le b e^{\varrho T/m}+R_T$ on the support of $\psi_{R_T,x_0}$. Thus \eqref{eq:scalar-positive-time-lower} gives $a_T\psi_{R_T,x_0}\le w(1,\cdot)$. Let $h$ solve $h'=g_T h-\kappa h^2$ with $h(1)=a_T$. Comparing $w$ with $h\psi_{R_T,x_0}$ by Lemma~\ref{lem:bump} and evaluating at $x_0$, where $\psi_{R_T,x_0}=1$, gives
\begin{equation}\label{eq:scalar-terminal-amplitude}
 w(T,x_0)\ge
 \frac{a_T e^{g_T(T-1)}}
 {1+(\kappa/g_T)a_T\bigl(e^{g_T(T-1)}-1\bigr)}
 \text{ for }|x_0|\le b e^{\varrho T/m}.
\end{equation}
By \eqref{eq:scalar-terminal-bump-parameters},
$(\varrho-g_T)T=D\Lambda/T\to0$ and
$R_T e^{-\varrho T/m}\to0$. Hence
\[
 a_T e^{g_T(T-1)}\to \eta_0b^{-m}e^{-\varrho}
 \text{ as }T\to\infty.
\]
It follows from \eqref{eq:scalar-terminal-amplitude} that
\begin{equation}\label{eq:scalar-terminal-limit}
 \liminf_{T\to\infty}
 \inf_{|x|\le b e^{\varrho T/m}}w(T,x)
 \ge
 \frac{\eta_0b^{-m}e^{-\varrho}}
 {1+(\kappa/\varrho)\eta_0b^{-m}e^{-\varrho}}.
\end{equation}
The right-hand side tends to $\varrho/\kappa$ as $b\downarrow0$. Choose $b=b_\theta>0$ so small that this lower bound exceeds $\theta$. Equation
\eqref{eq:scalar-terminal-limit} then supplies $T_\theta$ such that
$w(t,x)\ge\theta$ for $|x|\le b_\theta e^{\varrho t/m}$ and
$t\ge T_\theta$, proving \eqref{eq:scalar-critical-level-bounds}. If $t_j\to\infty$ and $|x_j|=o(e^{\varrho t_j/m})$, then $|x_j|<b_\theta e^{\varrho t_j/m}$ eventually for each $\theta<\varrho/\kappa$ with $\theta>0$. Hence $\liminf_j w(t_j,x_j)\ge\varrho/\kappa$. The spatially constant logistic solution starting at $M$ bounds $w$ above and tends to $\varrho/\kappa$. This proves the sequential limit and \eqref{eq:scalar-interior-convergence}, since $e^{\sigma t}=o(e^{\varrho t/m})$ for $\sigma<\varrho/m$. For $\sigma>\varrho/m$, \eqref{eq:sharp-scalar-upper} bounds the supremum in \eqref{eq:scalar-exterior-convergence} by $C_{23}e^{(\varrho-m\sigma)t}$.
\end{proof}

\section{Exponential spreading and selection}\label{sec:outer}

Throughout this section we assume \eqref{eq:compact-data} and use \eqref{eq:species-notation}. For $i\in\{1,2\}$ and $j=3-i$, equation \eqref{eq:system} reads
\begin{equation}\label{eq:outer-system}
 \partial_t w_i+D_iLw_i
 =\rho_iw_i(1-w_i-\alpha_iw_j)
 \text{ for }t>0\text{ and }x\in\mathbb R^n.
\end{equation}
Since $-\rho_i\alpha_iw_iw_j\le0$, comparison bounds $w_i$ above by the solution of \eqref{eq:scalar-logistic-problem} with $(D,\varrho,\kappa)=(D_i,\rho_i,\rho_i)$ and initial value $w_i(0,\cdot)$. Combining Lemma~\ref{lem:sharpupper} with $w_i\le1$ and the time-one bounds \eqref{eq:tails} of Lemma~\ref{lem:heat-bounds}, we obtain constants $C_{24}\ge1$ and $C_{25}>0$ such that
\begin{equation}\label{eq:outer-global-bounds}
 w_i(t,x)\le\min\left\{1,\frac{C_{24}e^{\rho_it}}{1+|x|^m}\right\},
 \qquad
 w_i(1,x)\ge\frac{C_{25}}{1+|x|^m}
 \text{ for }t\ge0,\ x\in\mathbb R^n.
\end{equation}

\subsection{The coefficient of the algebraic tail}
For $i=1,2$, $t\ge0$ and $x\in\R^n$ define
\[
 \begin{aligned}
 f_i(t,x)&=e^{-\rho_i t} w_i(t,x),\qquad M_i(t)=\int_{\R^n} f_i(t,y)\,dy ,\\
 g_i(t,x)&=\rho_i f_i(t,x)(w_i(t,x)+\alpha_iw_j(t,x)).
 \end{aligned}
\]
By \eqref{eq:outer-system} we have $\partial_t f_i+D_iLf_i=-g_i$ for $t>0$. Writing $f_i(t)$ for $f_i(t,\cdot)$, and likewise for $w_i$ and $g_i$ in the next formula, we obtain
\begin{equation}\label{eq:source}
 f_i(t)=P_{D_i}(t)w_i(0)-\int_0^t P_{D_i}(t-\tau)g_i(\tau)\,d\tau
 \quad\text{for }t\ge0 .
\end{equation}
The bounds $0\le w_i,w_j\le1$, \eqref{eq:outer-global-bounds} and mass preservation in \eqref{eq:source} give, for $t\ge0$ and $x\in\R^n$,
\begin{equation}\label{eq:mass-est}
 \begin{aligned}
 0\le g_i(t,x)&\le C_{26} f_i(t,x)
 \le C_{27}\min\{e^{-\rho_i t},(1+|x|)^{-m}\},\\
 M_i(t)&\le C_{28}e^{-\nu\rho_i t/m},\qquad
 M_i(t)=M_i(0)-\int_0^t\int_{\R^n}g_i(\tau,x)\,dx\,d\tau .
 \end{aligned}
\end{equation}
Indeed, splitting at $R=e^{\rho_i t/m}$ bounds $M_i(t)$ by a constant times $e^{-\rho_i t}R^n+R^{-\nu}=2e^{-\nu\rho_i t/m}$. Integrating \eqref{eq:source} in space gives the identity for $M_i(t)$. Since $M_i(0)>0$ and $M_i$ is continuous, $A_i=c_{n,s}D_i\int_0^\infty M_i(t)\,dt$ is finite and positive.

\begin{lemma}\label{lem:outer-tail}
There is a constant $C_{29}>0$ such that for every fixed $K>0$,
\begin{equation}\label{eq:outer-tail}
 \left||x|^m f_i(t,x)-c_{n,s}D_i\int_0^t M_i(\tau)\,d\tau\right|
 \le C_{29}|x|^{-m} e^{\rho t}+o(1)
\end{equation}
as $|x|\to\infty$, uniformly for $0\le t\le K\log |x|$. The remainder may depend on $K$.
\end{lemma}
\begin{proof}
Write $R=|x|$. For $|y|\le R^{1/2}$ and $0<h\le K\log R$, we have $|x-y|\ge R-R^{1/2}\ge(D_i h)^{1/\nu}$ for all sufficiently large $R$. Thus Lemma~\ref{lem:expansion} and the mean value theorem give, uniformly in $h,y$,
\[
 R^m p_s(D_i h,x-y)=c_{n,s}D_i h+
 O(hR^{-1/2}+h^2R^{-\nu}).
\]
Since $w_i(0,\cdot)$ has compact support, the initial term in \eqref{eq:source} multiplied by $R^m$ is $c_{n,s}D_i tM_i(0)+o(1)$. For the integral over $|y|\le R^{1/2}$ put $h=t-\tau$. The kernel error tends uniformly to zero, and $\int_0^\infty\int_{\R^n}g_i\le M_i(0)$ by \eqref{eq:mass-est}. On $R^{1/2}<|y|\le R/2$, \eqref{eq:stable-kernel-bounds} gives $R^m p_s(D_ih,x-y)\le C_{30}h$. Since $\int_{|y|>R^{1/2}}g_i(\tau,y)\,dy\le C_{32}R^{-\nu/2}$ uniformly in $\tau$, this annulus contributes, together with the extension of the leading mass integral to all $y$, at most $C_{31}t^2R^{-\nu/2}=o(1)$ for $t\le K\log R$.

On $|y|>R/2$, \eqref{eq:outer-global-bounds} gives $f_i(\tau,y)=O(R^{-m})$ and $w_i(\tau,y)+\alpha_i w_j(\tau,y)=O(R^{-m}e^{\rho\tau})$. Hence $g_i(\tau,y)\le C_{33}R^{-2m}e^{\rho\tau}$. Integrating the kernel in $y$ first and using $\int_0^t e^{\rho\tau}\,d\tau\le e^{\rho t}/\rho$ bounds the rescaled convolution over this region by $C_{29}R^{-m}e^{\rho t}$. For the two leading terms we have
\[
 tM_i(0)-\int_0^t(t-\tau)\int_{\R^n}g_i(\tau,y)\,dy\,d\tau
 =\int_0^t M_i(\tau)\,d\tau ,
\]
by \eqref{eq:mass-est}. At $t=0$ compact support gives the conclusion directly.
\end{proof}

\subsection{Limits at points on the exponential scale}
At $x_k=\ell(t_k)y_k$ with $t_k\to\infty$ and $y_k\to y\ne0$, we study the translates $w_i(t_k+\tau,x_k+x)$. Translation preserves $L$. We shall use \eqref{eq:outer-tail} to prescribe the behaviour of each limit as $\tau\to-\infty$.

\begin{lemma}\label{lem:orbit}
Let $I=\{i:\rho_i=\rho\}$ and prescribe $a_i^*>0$ for $i\in I$. There is a unique entire mild solution $W=(W_1,W_2)$ of \eqref{eq:system} with values in $[0,1]^2$ such that $W_j\equiv0$ for $j\notin I$ and
\begin{equation}\label{eq:back}
 \lim_{\tau\to-\infty}\|e^{-\rho\tau}W_i(\tau,\cdot)-a_i^*\|_\infty=0
 \quad\text{for }i\in I .
\end{equation}
It is spatially constant. For $I=\{i\}$ its nonzero entry is $a_i^*e^{\rho\tau}/(1+a_i^*e^{\rho\tau})$.
\end{lemma}
\begin{proof}
Put $a_j^*=0$ for $j\notin I$. Solve
\[
 B_i'=-B_i(B_i+\alpha_iB_j),\qquad B_i(0)=a_i^*
 \quad\text{for }h\ge0,\quad i=1,2,\quad j=3-i,
\]
where the prime denotes differentiation in $h$. The coordinate axes are invariant. Comparison with $B_i'=-B_i^2$ gives $0\le B_i(h)\le a_i^*/(1+a_i^*h)$ for every $h\ge0$. Set $W_i(\tau,x)=e^{\rho\tau}B_i(e^{\rho\tau})$. Substitution gives \eqref{eq:system}, and continuity of $B_i$ at zero gives \eqref{eq:back}. If $I=\{i\}$, then $B_j\equiv0$ and equality holds in the scalar bound.

For uniqueness let $W,\widetilde W$ be two such solutions. Set $Q_i(\tau,x)=e^{-\rho\tau}W_i(\tau,x)$, $\widetilde Q_i(\tau,x)=e^{-\rho\tau}\widetilde W_i(\tau,x)$ and $D(\tau)=\max_{i\in I}\|Q_i(\tau,\cdot)-\widetilde Q_i(\tau,\cdot)\|_\infty$. By \eqref{eq:back} both pairs are bounded on $(-\infty,0]\times\R^n$. For $i\in I$ the reaction for $Q_i$ is $-\rho e^{\rho\tau}Q_i(Q_i+\alpha_iQ_j)$, whose Lipschitz constant on the common range is bounded by $C_{34}e^{\rho\tau}$. Contraction of $P_{D_i}$ gives
\[
 D(\tau)\le D(-T)+C_{34}\int_{-T}^\tau e^{\rho h}D(h)\,dh
 \quad\text{for }-T\le\tau\le0 .
\]
Gronwall's inequality gives $D(\tau)\le D(-T)\exp(C_{34}/\rho)$ for $-T\le\tau\le0$. Since $D(-T)\to0$ as $T\to\infty$ by \eqref{eq:back}, the solutions coincide for $\tau\le0$. Lemma~\ref{lem:wellposedness} gives equality for $\tau>0$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:outer-main} and \eqref{eq:equal-profile}]
Take $t_k\to\infty$, $y_k\to y\ne0$ and $x_k=\ell(t_k)y_k$. Write $w=(w_1,w_2)$. By Lemma~\ref{lem:compactness}, along a subsequence $w(t_k+\tau,x_k+x)$ converges locally uniformly in $(\tau,x)$ to an entire solution $W$. For each fixed $(\tau,x)$ we have $|x_k+x|^m e^{-\rho t_k}\to |y|^m$, so \eqref{eq:outer-global-bounds} gives $W_j(\tau,x)=0$ if $\rho_j<\rho$. Now let $\rho_i=\rho$ and fix $\tau\le0$. For large $k$, $0\le t_k+\tau\le(2m/\rho)\log|x_k+x|$. Apply \eqref{eq:outer-tail} at $(t_k+\tau,x_k+x)$ and divide by $|x_k+x|^m e^{-\rho t_k}$. Passing to the limit using \eqref{eq:mass-coeff} yields
\[
 \left| e^{-\rho\tau}W_i(\tau,x)-A_i |y|^{-m}\right|
 \le C_{29}|y|^{-2m}e^{\rho\tau}.
\]
The right side is independent of $x$. Taking the supremum over $x$ and then letting $\tau\to-\infty$ gives \eqref{eq:back} with $a_i^*=A_i|y|^{-m}$. If $\rho_i>\rho_j$, Lemma~\ref{lem:orbit} gives $W_i(0,0)=\Pi_i(|y|)$. If $r=1$, the translate $Y(\tau-m\log|y|)$ has the prescribed coefficients $A_i|y|^{-m}$ by \eqref{eq:limit-ode}. Uniqueness in Lemma~\ref{lem:orbit} gives $W_i(0,0)=\mathcal P_i(|y|)$.

If convergence failed on $\delta\le|y|\le M$, we could choose $t_k\to\infty$ and $y_k$ in this annulus with the error bounded below by a positive constant. Passing to a subsequence with $y_k\to y$, the preceding identification of $W(0,0)$ and continuity of the profiles contradict that bound. For $|y|>M$, \eqref{eq:outer-global-bounds} gives $w_i(t,\ell(t)y)\le C_{24}M^{-m}$ for $t\ge1$. Since the limiting profiles vanish at infinity, letting $M\to\infty$ proves \eqref{eq:outer-main} and \eqref{eq:equal-profile}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:persistence}]
By \eqref{eq:limit-ode}, both entries of $Y$ are positive at each finite time. Their minimum on $[-m\log M,-m\log\delta]$ is positive. Uniform convergence in \eqref{eq:equal-profile} therefore gives \eqref{eq:persistence-main}. Put $J=Y_2/Y_1$. By \eqref{eq:limit-ode},
\[
 (\log J)'=(a-1)Y_1(J-k_1),\qquad
 J(-\infty)=A_2/A_1.
\]
If $A_2/A_1<k_1$, fix $\tau_0$ with $J(\tau_0)<k_1$. The ratio equation gives $J(\tau)\le J(\tau_0)$ for $\tau\ge\tau_0$. Since $Y_1'\ge Y_1(1-(1+ak_1)Y_1)$ there, $Y_1$ has a positive lower bound. Thus $(\log J)'$ is bounded above by a negative constant and $J(\tau)\to0$ as $\tau\to\infty$. Comparing $Y_1'=Y_1(1-(1+aJ)Y_1)$ with the logistic equations for $0\le J\le\varepsilon$ at large times and then letting $\varepsilon\downarrow0$ gives $Y_1\to1$. For $A_2/A_1>k_1$ use $Y_1/Y_2$ and interchange $a,b$. At equality the initial values in Lemma~\ref{lem:orbit} satisfy $B_2(0)=k_1B_1(0)$. This line is invariant, so $Y_2=k_1Y_1$ and $Y_1'=Y_1(1-(1+ak_1)Y_1)$. Since $(1+ak_1)^{-1}=p$ and $k_1p=q$, we obtain \eqref{eq:orbit-end}.
\end{proof}

\subsection{The region inside the outer levels}
\begin{lemma}\label{lem:inward}
Suppose $\rho_i>\rho_j$ and $\rho_j/m<\kappa<\rho_i/m$. If $T\to\infty$, $|x_T|\ge e^{\kappa T}$ and $|x_T|/\ell(T)\to0$, then $w_i(T,x_T)\to1$ and $w_j(T,x_T)\to0$.
\end{lemma}
\begin{proof}
Put $R_T=T^{1/s}$ and $r_T=|x_T|$. Since $R_T/r_T\le T^{1/s}e^{-\kappa T}\to0$, we have $r_T/2\le|y|\le2r_T$ throughout $B_{R_T}(x_T)$ for large $T$. Thus \eqref{eq:outer-global-bounds} gives, with $C_{35},C_{36}$ independent of $T,x_T$,
\[
 w_i(1,y)\ge C_{35}r_T^{-m},\qquad
 w_j(\tau,y)\le C_{36} r_T^{-m} e^{\rho_j \tau}
 \quad\text{for }1\le\tau\le T .
\]
With $\Lambda$ from Lemma~\ref{lem:bump}, set
\[
 b_T(\tau)=D_i\Lambda T^{-2}+\rho_i\alpha_i C_{36} r_T^{-m}e^{\rho_j\tau}.
\]
Let $h$ solve $h'=(\rho_i-b_T)h-\rho_i h^2$ on $[1,T]$ with $h(1)=C_{35}r_T^{-m}$. Write $\psi_T=\psi_{R_T,x_T}$. On $B_{R_T}(x_T)$ we have $D_i\Lambda R_T^{-2s}+\rho_i\alpha_iw_j\le b_T$. By \eqref{eq:compact-profile-bound} and $\psi_T^2\le\psi_T$, it follows that $h\psi_T$ is a subsolution of \eqref{eq:outer-system} with $w_j$ fixed. Outside the ball, $\psi_T=0$ and $L\psi_T\le0$. Since $h(1)\psi_T\le w_i(1,\cdot)$ and $\psi_T(x_T)=1$, Lemma~\ref{lem:linear-comparison} gives $w_i(T,x_T)\ge h(T)$. With $b_T^*=\int_1^T b_T(\tau)\,d\tau$, we obtain
\[
 b_T^*\le D_i\Lambda/T+C_{37}e^{(\rho_j-m\kappa)T}\to0,\qquad
 h(T)^{-1}\le e^{b_T^*}\left(C_{35}^{-1}r_T^m e^{-\rho_i(T-1)}+1\right).
\]
The second inequality follows by integrating $(h^{-1})'=-(\rho_i-b_T)h^{-1}+\rho_i$. Since $r_T^m e^{-\rho_i T}=(r_T/\ell(T))^m\to0$, it gives $\liminf_{T\to\infty}h(T)\ge1$. Thus $h(T)\le w_i(T,x_T)\le1$ implies $w_i(T,x_T)\to1$. Also $w_j(T,x_T)\le C_{36} e^{(\rho_j-m\kappa)T}\to0$.
\end{proof}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:outer}]
For every point of the annulus in \eqref{eq:annulus-main} we have $|x|/\ell(t)\le e^{(\kappa_2-\rho_i/m)t}$. This bound tends to zero uniformly as $t\to\infty$. Hence Lemma~\ref{lem:inward} with $\kappa=\kappa_1$ gives \eqref{eq:annulus-main} by the sequential criterion. If the first inclusion in \eqref{eq:outer-set} failed, there would be times $T\to\infty$ and points $x_T$ in the indicated annulus with $w_i(T,x_T)<\theta$. Along a subsequence $|x_T|/\ell(T)\to z\in[0,l_{i,\theta}-\varepsilon]$. For $z=0$ Lemma~\ref{lem:inward} gives $w_i(T,x_T)\to1$. For $z>0$, \eqref{eq:outer-main} gives $w_i(T,x_T)\to\Pi_i(z)\ge\Pi_i(l_{i,\theta}-\varepsilon)>\theta$. Both limits contradict the choice of $x_T$. The outer inclusion follows from \eqref{eq:outer-main} and $\Pi_i(l_{i,\theta}+\varepsilon)<\theta$. Letting $\varepsilon\downarrow0$ gives \eqref{eq:outer-radius}.
\end{proof}

\subsection{Selection for equal diffusion coefficients}\label{sec:selection}

Assume $d=1$ in addition to \eqref{eq:compact-data}. In Theorem~\ref{thm:selection}, the extra hypothesis \eqref{eq:ratio-data} holds at every point of $\R^n$. In particular, that theorem requires $v_0(x)=0$ wherever $u_0(x)=0$.

\begin{lemma}\label{lem:ratio-identity}
Let $[t_0,t_1]$ be a finite interval in the time domain of a bounded mild solution $(u,v)$ of \eqref{eq:system} with $d=1$. Let $h\in C^1([t_0,t_1])$ be nonnegative. Define
$\zeta_*(t,x)=v(t,x)-h(t)u(t,x)$ for
$(t,x)\in[t_0,t_1]\times\mathbb R^n$. Then
\begin{equation}\label{eq:ratio-identity}
\begin{split}
(\zeta_*)_t+L\zeta_*
={}&\bigl[1+((ra-2)h-b)u-\zeta_*\bigr]\zeta_*\\
&+hu\bigl[(1-r)+((r-b)+(ra-1)h)u\bigr]-h'u
\end{split}
\end{equation}
in the mild sense on $[t_0,t_1]\times\mathbb R^n$.
\end{lemma}

\begin{proof}
Since the two diffusion operators agree, subtracting $h$ times the first
equation from the second gives
\[
(\zeta_*)_t+L\zeta_*
=v(1-v-bu)-hru(1-u-av)-h'u.
\]
Substitute $v=hu+\zeta_*$ and collect the terms containing $\zeta_*$ to obtain \eqref{eq:ratio-identity}. For the mild formulation multiply the formula for $u$ on $[t_0,t]$ by $h(t)$ and insert $h(t)=h(\tau)+\int_\tau^t h'(\eta)\,d\eta$ in the integral term and the same identity at $\tau=t_0$ in the initial term. Fubini's theorem and $P_1(t-\eta)P_1(\eta-\tau)=P_1(t-\tau)$ combine the terms containing $h'$ into $\int_{t_0}^tP_1(t-\eta)h'(\eta)u(\eta,\cdot)\,d\eta$. All integrands are bounded in norm on the finite time interval. Subtracting the resulting formula from that for $v$ gives the stated sign of $-h'u$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:selection}]
Take $h(t)=q_0e^{-\mu t}$, where $\mu$ is given by \eqref{eq:ratio-parameters} and equals zero if $r=1$. The term independent of $\zeta_*$ in \eqref{eq:ratio-identity} is
\[
 hu\bigl[1-r+\mu+((r-b)+(ra-1)h)u\bigr].
\]
The bracket is affine in $u$. Its values at zero and one are $1-r+\mu\le0$ and $1-b+\mu+(ra-1)h\le1-b+\mu+(ra-1)q_0\le0$, respectively. Hence the source is nonpositive throughout $0\le u\le1$. In \eqref{eq:ratio-identity} the coefficient $1+((ra-2)h-b)u-\zeta_*$ is bounded, and \eqref{eq:ratio-data} gives $\zeta_*(0,\cdot)\le0$. Lemma~\ref{lem:comparison} therefore yields
\begin{equation}\label{eq:ratio-all}
 v(t,x)\le q_0e^{-\mu t}u(t,x)\quad\text{for }t\ge0,\ x\in\R^n .
\end{equation}

Take any $t_j\to\infty$ and $|x_j|=o(e^{rt_j/m})$. For $r>1$ we have $\mu>0$, hence $v(t_j,x_j)\to0$. Fix $T>0$ and let $\Lambda_T=1+aq_0e^{-\mu T}$. By \eqref{eq:ratio-all},
\[
 u_t+Lu\ge ru(1-\Lambda_T u)\quad\text{for }t\ge T,\ x\in\R^n .
\]
By Lemma~\ref{lem:heat-bounds} choose $f_T\in C_c(\R^n)$ with $0\le f_T\le u(T,\cdot)$ and $f_T\not\equiv0$. Let $w$ solve \eqref{eq:scalar-logistic-problem} with $(D,\varrho,\kappa)=(1,r,r\Lambda_T)$ and $w_0=f_T$. Then $u(t,\cdot)\ge w(t-T,\cdot)$ for $t\ge T$. For fixed $T$, $|x_j|=o(e^{r(t_j-T)/m})$, so Lemma~\ref{lem:scalar} gives $\liminf_j u(t_j,x_j)\ge1/\Lambda_T$. Letting $T\to\infty$ and using $u\le1$ gives $u(t_j,x_j)\to1$.

For $r=1$ let $w$ solve \eqref{eq:scalar-logistic-problem} with $(D,\varrho,\kappa)=(1,1,1+aq_0)$ and $w_0=u_0$. By \eqref{eq:ratio-all}, $w\le u$. By Lemma~\ref{lem:compactness}, along a subsequence $(u,v)(t_j+t,x_j+x)$ converges locally uniformly to an entire solution $(U_*,V_*)$. For each fixed $(t,x)$ we have $|x_j+x|=o(e^{(t_j+t)/m})$. Applying Lemma~\ref{lem:scalar} to $w$ and passing to the limit in \eqref{eq:ratio-all} yields on $\R\times\R^n$
\[
 1\ge U_*\ge\ell_0=(1+aq_0)^{-1},\qquad 0\le V_*\le q_0 U_* .
\]
Set $\delta_0=b-1-(a-1)q_0>0$. On $[-T,0]$ use $h_T(t)=q_0 e^{-\delta_0\ell_0(t+T)}$ in \eqref{eq:ratio-identity} for this entire solution. The forcing term is
\[
 h_T U_*\bigl[\delta_0\ell_0-(b-1-(a-1)h_T)U_*\bigr]\le0.
\]
At $t=-T$ we have $V_*-h_TU_*\le0$. Lemma~\ref{lem:comparison} gives $V_*(0,x)\le q_0e^{-\delta_0\ell_0T}U_*(0,x)\le q_0e^{-\delta_0\ell_0T}$. Letting $T\to\infty$ yields $V_*(0,\cdot)=0$. Replacing $(U_*,V_*)(t,x)$ by $(U_*,V_*)(t+t_0,x)$ for arbitrary $t_0\in\R$ gives $V_*\equiv0$. On $[-T,0]$ the solution of $y'=y(1-y)$ with $y(-T)=\ell_0$ bounds $U_*$ below. Since $y(0)\to1$ as $T\to\infty$ and $U_*\le1$, we obtain $U_*(0,\cdot)=1$.

Every subsequence therefore has a further subsequence along which $(u,v)(t_j,x_j)\to(1,0)$. This proves convergence for the original sequence and hence \eqref{eq:selection-main}. If $r=1$, integration of \eqref{eq:ratio-all} in \eqref{eq:mass-coeff} gives $A_2\le q_0A_1<k_1A_1$. The limit in \eqref{eq:orbit-end} is then $(1,0)$. For $r>1$ we have $\Pi_1(0)=1$. If uniform convergence failed on $\R^n$, choose $t_j\to\infty$ and $y_j$ with the profile error bounded below by a fixed positive number. By \eqref{eq:outer-main} or \eqref{eq:equal-profile} we must have $|y_j|\to0$. Taking $x_j=\ell(t_j)y_j$, the interior limit just proved and continuity of the profiles at zero contradict this error bound.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:proportional}]
If $\lambda<k_1$, take $q_0$ with $\lambda\le q_0<k_1$ and apply
Theorem~\ref{thm:selection}. If $\lambda>k_1$, interchange $u,v$
and $a,b$. The inequality $\lambda^{-1}<k_1^{-1}$ gives the
required ratio condition for $v$.

Suppose $\lambda=k_1$. The constants in \eqref{eq:coexistence-state}
satisfy $p+aq=bp+q=1$ and $q/p=k_1$. Let $\zeta$ solve
\[
\zeta_t+L\zeta=\zeta(1-\zeta),\qquad \zeta(0,x)=f(x)/p
\quad\text{for }t>0,\ x\in\R^n.
\]
Substitution shows that $(p\zeta,q\zeta)$ solves \eqref{eq:system} with
initial values $(f,k_1f)$. Uniqueness in
Lemma~\ref{lem:wellposedness} identifies $(u,v)=(p\zeta,q\zeta)$.
By Lemma~\ref{lem:scalar}, $\zeta\to1$ uniformly on $|x|\le e^{\sigma t}$ for $0<\sigma<1/m$, giving $(p,q)$ in \eqref{eq:proportional-main}. For every $\lambda>0$, scalar comparison and Lemma~\ref{lem:sharpupper} give $u+v=O(e^{(1-m\sigma)t})$ on $|x|\ge e^{\sigma t}$ for $\sigma>1/m$. The lower bound \eqref{eq:persistence-main} follows from Theorem~\ref{thm:persistence}.
\end{proof}

Define $S(t,x)=u(t,x)+v(t,x)$ for $t\ge0$, $x\in\R^n$, and set
$K=(a+b+2)/4$. For $\theta>0$, let
\[
E^S_\theta(t)=\{x\in\R^n:S(t,x)\ge\theta\}
\quad\text{for }t\ge0.
\]
\begin{proposition}\label{prop:total-density}
Assume $d=r=1$ and \eqref{eq:compact-data}. For every
$\theta\in(0,1/K)$, there are $b_\theta,B_\theta,T_\theta>0$ such that
\[
 B_{b_\theta e^{t/m}}\subset E^S_\theta(t)
 \subset\overline B_{B_\theta e^{t/m}}
 \quad\text{for }t\ge T_\theta.
\]
\end{proposition}
\begin{proof}
Adding the two equations of \eqref{eq:system} gives
\[
S_t+LS=S-S^2-(a+b-2)uv
\quad\text{for }t>0,\ x\in\R^n.
\]
Since $0\le uv\le S^2/4$, we obtain
\[
S-KS^2\le S_t+LS\le S-S^2
\quad\text{for }t>0,\ x\in\R^n.
\]
For $\kappa=K,1$ let $Z_\kappa$ solve \eqref{eq:scalar-logistic-problem} with $D=\varrho=1$ and initial value $u_0+v_0$. By Lemma~\ref{lem:linear-comparison}, $Z_K\le S\le Z_1$. Since $0<\theta<1/K<1$, we can use \eqref{eq:scalar-critical-level-bounds} from Lemma~\ref{lem:scalar} at level $\theta$ for both solutions. The inner inclusion follows from $Z_K\le S$ and the outer inclusion from $S\le Z_1$.
\end{proof}

\section{Bistable waves and radial spreading}
\subsection{Existence of a monotone wave}\label{sec:waves}

To verify the counterpropagation condition for the wave, we first show that data bounded below on a half-line approach the upper equilibrium on every linearly expanding half-line. Let $N\in\{1,2\}$. For $x,y\in\R^N$ write $x\ll y$ or $y\gg x$ if $x_i<y_i$ for every $i$, and $[x,y]=\{z:x\le z\le y\}$. An equilibrium of $z'=G(z)$ is a zero of $G$.

Let $B\in\mathbb R^N$ satisfy $B\gg0$, and let
$G=(G_1,\ldots,G_N)$ be a continuously differentiable
$\mathbb R^N$-valued function on a neighborhood of the rectangle
$[0,B]$. Suppose that
\begin{equation}\label{eq:wave-monostable-assumptions}
 G(0)=G(B)=0,\qquad
 \partial_{z_j}G_i(z)\ge0\ \text{for }1\le i\ne j\le N,\ z\in[0,B].
\end{equation}
Let $L_1=(-\partial_{xx})^s$ be the one-dimensional fractional
Laplacian with the normalisation in \eqref{eq:operator}.
Fix $D_i>0$ for $1\le i\le N$ and consider
\begin{equation}\label{eq:wave-monostable-system}
 \partial_t z_i+D_iL_1z_i=G_i(z)
 \quad\text{for }t>0,\ x\in\mathbb R,\ 1\le i\le N.
\end{equation}
By \eqref{eq:wave-monostable-assumptions}, the map $z\mapsto G(z)+\lambda z$ is order preserving on $[0,B]$ if $\lambda\ge\max_i\sup_{[0,B]}|\partial_{z_i}G_i|$. Its values then lie between $0$ and $\lambda B$. The contraction argument of Lemma~\ref{lem:compact-open-flow} with these bounds gives global solutions for continuous initial profiles in $[0,B]$. The positive-part estimate of Lemma~\ref{lem:competitive-comparison} gives order preservation.

\begin{lemma}\label{lem:wave-monostable-propagation}
Assume \eqref{eq:wave-monostable-assumptions}. Suppose that $0$ and
$B$ are the only equilibria in $[0,B]$, and that $J=DG(0)$ has a
positive eigenvalue $\lambda$ with an eigenvector $e\gg0$. Let
$z_0:\R\to[0,B]$ be continuous with $z_0(x)\ge h$ for every $x\ge0$ and some $h\gg0$. The solution $z$ of \eqref{eq:wave-monostable-system} with $z(0,\cdot)=z_0$ satisfies
\begin{equation}\label{eq:wave-monostable-infinite-speed}
 \lim_{t\to\infty}\sup_{x\ge-ct}|z(t,x)-B|=0
 \quad\text{for every }c>0.
\end{equation}
\end{lemma}

\begin{proof}
Normalise $e$ by $\max_{1\le i\le N}e_i=1$. By differentiability and
$Je=\lambda e$, there is $\delta>0$ such that
\begin{equation}\label{eq:wave-perron-lower}
 \delta e\le B,\qquad G(\zeta e)\ge\frac\lambda2\zeta e
 \quad\text{for }0\le\zeta\le\delta.
\end{equation}
On the face $z_i=0$, cooperation gives $G_i(z)\ge G_i(0)=0$. Boundedness of $\partial_{z_i}G_i$ therefore gives $G_i(z)\ge-C_{38}z_i$ on $[0,B]$ for some $C_{38}>0$. Lemma~\ref{lem:linear-comparison} and the lower kernel bound of Lemma~\ref{lem:semigroup} yield $C_{39}>0$ such that
\begin{equation}\label{eq:wave-halfline-seed}
 z_i(1,x)\ge e^{-C_{38}}h_i
       \int_y^{y+1}p_s(D_i,x-\zeta)\,d\zeta
 \ge C_{39}\phi(x-y)
 \quad\text{for }x\in\mathbb R,\ y\ge0,\ 1\le i\le N.
\end{equation}
Here $\phi(x)=(1+|x|^{1+2s})^{-1}$ is the function in
\eqref{eq:algebraic-profile} with $n=1$. The second inequality follows
because $|x-\zeta|\le |x-y|+1$ on the interval of integration. Thus
the same constant works for every centre $y\ge0$.

Write $m_1=1+2s$ and $D_*=\max_{1\le i\le N}D_i$. Choose
$\kappa>0$ and $R_0\ge1$ so that
\[
 m_1\kappa+D_*C_{19}R_0^{-2s}\le\lambda/2.
\]
Choose $A>0$ small enough that $A\le\delta$ and
$AR_0^{m_1}\le C_{39}$. For each $y\ge0$, define
\begin{equation}\label{eq:wave-expanding-comparison}
 \underline z^{\,y}(t,x)
 =Ae\,\phi\!\left(\frac{x-y}{R_0e^{\kappa t}}\right)
 \quad\text{for }t\ge0,\ x\in\mathbb R.
\end{equation}
With $R(t)=R_0e^{\kappa t}$, differentiating $\phi((x-y)/R(t))$ gives $\partial_t\underline z^{\,y}_i\le m_1\kappa\underline z^{\,y}_i$. By \eqref{eq:scaled-profile-generator-bound} in Lemma~\ref{lem:profile},
\[
 D_iL_1\underline z^{\,y}_i
 \le D_*C_{19}R_0^{-2s}\underline z^{\,y}_i.
\]
Since $m_1\kappa+D_*C_{19}R_0^{-2s}\le\lambda/2$ and $A\phi\le\delta$, the sum of the time and diffusion terms is at most $(\lambda/2)\underline z^{\,y}_i\le G_i(\underline z^{\,y})$ by \eqref{eq:wave-perron-lower}. Thus \eqref{eq:wave-expanding-comparison} is a mild subsolution of \eqref{eq:wave-monostable-system}. At time zero,
$\phi((x-y)/R_0)\le R_0^{m_1}\phi(x-y)$, so
\eqref{eq:wave-halfline-seed} gives
$\underline z^{\,y}(0,x)\le z(1,x)$. Comparison yields
$z(t+1,x)\ge\underline z^{\,y}(t,x)$ for every $y\ge0$.
Set $\eta=A/2$. Taking $y=x$ when $x\ge0$, and $y=0$ otherwise, we conclude that
\begin{equation}\label{eq:wave-positive-halfline}
 z(t+1,x)\ge\eta e
 \quad\text{for }t\ge0,\ x\ge-R_0e^{\kappa t}.
\end{equation}

Let $Y$ solve $Y'=G(Y)$ with $Y(0)=\eta e$. By \eqref{eq:wave-perron-lower}, $G(\eta e)\gg0$, so $Y(h)\gg Y(0)$ for all sufficiently small $h>0$. Order preservation gives $Y(t+h)\ge Y(t)$ for all $t\ge0$. Thus $Y(t)$ increases to a limit in $[\eta e,B]$. Continuity of the flow fixes this limit at every positive time. The only equilibrium in $[\eta e,B]$ is $B$, so
\begin{equation}\label{eq:wave-ode-amplification}
 \lim_{T\to\infty}Y(T)=B.
\end{equation}

Choose $\chi\in C_c^\infty(\mathbb R)$ with $0\le\chi\le1$,
$\chi=1$ on $[-1/2,1/2]$, and $\supp\chi\subset[-1,1]$.
For $R>0$, let $Z^R$ solve \eqref{eq:wave-monostable-system} with
$Z^R(0,x)=\eta e\chi(x/R)$. For every fixed $T>0$, local continuity
of the solution map gives
\begin{equation}\label{eq:wave-ball-amplification}
 \lim_{R\to\infty}Z^R(T,0)=Y(T).
\end{equation}
Indeed, $\eta e\chi(\cdot/R)\to\eta e$ uniformly on compact intervals, and the corresponding homogeneous solution is $Y$. The argument in Lemma~\ref{lem:compact-open-flow} applies to \eqref{eq:wave-monostable-system} since the profiles take values in the fixed rectangle $[0,B]$ and $G$ is Lipschitz there. This proves \eqref{eq:wave-ball-amplification}.

Fix $c,T,R>0$. For all large $t$ we have $t>T+1$ and $ct+R\le R_0e^{\kappa(t-T-1)}$. Hence by \eqref{eq:wave-positive-halfline}, $z(t-T,\cdot)\ge\eta e$ on $[x-R,x+R]$ for every $x\ge-ct$. Comparison with $Z^R$ translated to $x$ gives
\[
 z(t,x)\ge Z^R(T,0)
 \quad\text{for every }x\ge-ct
\]
for those times. Taking the lower limit as $t\to\infty$, then letting
$R\to\infty$ in \eqref{eq:wave-ball-amplification}, and finally
$T\to\infty$ in \eqref{eq:wave-ode-amplification}, proves
\eqref{eq:wave-monostable-infinite-speed}, because $z\le B$.
\end{proof}

For the competition system we now write $F$ for the reaction in the variables $z=(u,1-v)$, denoted by $H$ in \eqref{eq:cooperative-reaction}. In one dimension,
\begin{equation}\label{eq:wave-cooperative-system}
 \partial_t z_i+D_iL_1z_i=F_i(z)
 \quad\text{for }t>0,\ x\in\mathbb R,\ i\in\{1,2\},
\end{equation}
where $(D_1,D_2)=(d,1)$ and
\begin{equation}\label{eq:wave-cooperative-reaction}
 F_1(z_1,z_2)=rz_1(1-a-z_1+az_2),\qquad
 F_2(z_1,z_2)=(1-z_2)(bz_1-z_2).
\end{equation}
The off-diagonal derivatives are $ra z_1\ge0$ and
$b(1-z_2)\ge0$ on the unit square. Write
\begin{equation}\label{eq:wave-equilibria}
 \beta=(1,1),\qquad \alpha_0=(0,1),\qquad
 \alpha_*=(p,1-q),\qquad
 p=\frac{a-1}{ab-1},\qquad q=\frac{b-1}{ab-1}.
\end{equation}

\begin{lemma}\label{lem:exist-wave}
There exists a continuous monotone wave with a real speed and end states \eqref{eq:wave-endstates}.
\end{lemma}
\begin{proof}
We apply Fang and Zhao \cite[Theorem~3.4]{FangZhao2015} to the semiflow $Q_t$ of \eqref{eq:wave-cooperative-system} on $\mathcal C=C(\R,[0,\beta])$ with the compact-open topology. Lemma~\ref{lem:compact-open-flow} gives joint continuity, translation invariance, order preservation and compactness of $Q_t$ for $t>0$. This verifies \textup{(A1)}, \textup{(A3)} and \textup{(A4)}. We next check \textup{(A5)} for every $Q_t$ with $t>0$ and \textup{(A6)} for $Q_1$.

The spatially homogeneous equilibria are exactly
$0,\beta,\alpha_0,\alpha_*$. To check the fixed points of every
time-$t$ map, consider the original homogeneous system
\[
 u'=ru(1-u-av),\qquad v'=v(1-v-bu).
\]
In the positive quadrant its Dulac multiplier $1/(uv)$ has divergence
\begin{equation}\label{eq:wave-dulac}
 \partial_u\!\left(\frac{r(1-u-av)}{v}\right)
 +\partial_v\!\left(\frac{1-v-bu}{u}\right)
 =-\frac rv-\frac1u<0.
\end{equation}
By Green's theorem, a periodic orbit in the positive quadrant would enclose a region on which the integral of \eqref{eq:wave-dulac} is zero, contradicting its strict negativity. On the axes the equations are scalar logistic equations. Hence the spatially constant fixed points of $Q_t$ for any $t>0$ are precisely the equilibria in \eqref{eq:wave-equilibria} together with $0$. The intermediate equilibria are unordered since $(\alpha_0)_1=0<p=(\alpha_*)_1$ and $(\alpha_0)_2=1>1-q=(\alpha_*)_2$.

At the two endpoint equilibria, differentiation gives
\begin{equation}\label{eq:wave-endpoint-jacobians}
 DF(0)=\begin{pmatrix}r(1-a)&0\\ b&-1\end{pmatrix},\qquad
 DF(\beta)=\begin{pmatrix}-r&ra\\0&1-b\end{pmatrix}.
\end{equation}
Choose positive vectors $e^0,e^\beta$ satisfying
$e^0_2>be^0_1$ and $e^\beta_1>ae^\beta_2$. By
\eqref{eq:wave-endpoint-jacobians}, $DF(0)e^0\ll0$ and
$DF(\beta)e^\beta\ll0$. After normalising these vectors,
differentiability gives
$F(\eta e^0)\ll0$ and
$F(\beta-\eta e^\beta)\gg0$ for all sufficiently small
$\eta>0$. Order preservation for the homogeneous ordinary
differential equation consequently gives
\[
 Q_t(\eta e^0)\ll\eta e^0,\qquad
 Q_t(\beta-\eta e^\beta)\gg\beta-\eta e^\beta
 \quad\text{for }t>0.
\]
These are precisely strong stability from above at $0$ and from
below at $\beta$, as required in the bistability hypothesis of
Fang and Zhao.

For counterpropagation at $\alpha_0$, the interval $[\alpha_0,\beta]$ has $z_2\equiv1$ and $u_t+dL_1u=ru(1-u)$. The interval $[0,\alpha_0]$ has $u\equiv0$ and $v_t+L_1v=v(1-v)$. In the data of \cite[(2.4)--(2.8)]{FangZhao2015}, the constant value of $u$ on the right half-line is $1-\delta_\beta e^\beta_1$ and that of $v$ on the left half-line is $1-\delta_0 e^0_2$, where $\delta_\beta,\delta_0$ are sufficiently small endpoint stability radii. Both values are positive. Each scalar reaction has only the zeros $0,1$ on $[0,1]$ and has positive derivative at zero. Lemma~\ref{lem:wave-monostable-propagation} with $N=1$, after reflection for $v$, gives convergence to one on every linearly expanding half-line. In particular, \eqref{eq:wave-monostable-infinite-speed} holds along integer times, so both spreading speeds of $Q_1$ at $\alpha_0$ are $+\infty$.

For $\alpha_*$, direct differentiation gives
\begin{equation}\label{eq:wave-interior-jacobian}
 J_*=DF(\alpha_*)
 =\begin{pmatrix}-rp&rap\\bq&-q\end{pmatrix},\qquad
 \det J_*=rpq(1-ab)<0.
\end{equation}
Both off-diagonal entries are positive. Hence its larger real
eigenvalue is positive and has an eigenvector with both components
positive. On $[\alpha_*,\beta]$, put $y=z-\alpha_*$.
The reaction $G^+(y)=F(\alpha_*+y)$ is cooperative on
$[0,\beta-\alpha_*]$, has derivative $J_*$ at zero, and has
exactly two equilibria there. On $[0,\alpha_*]$, put
$y=\alpha_*-z$. The reaction
$G^-(y)=-F(\alpha_*-y)$ has the same derivative $J_*$ at
zero, is cooperative on $[0,\alpha_*]$, and again has exactly
two equilibria there. Indeed, the remaining intermediate
equilibrium $\alpha_0$ belongs to neither rectangle, by the
unordered relation established above.

For the two half-line profiles at $\alpha_*$, choose the endpoint stability radius $\delta>0$ so small that $\delta e^0\ll\alpha_*$ and $\beta-\delta e^\beta\gg\alpha_*$. The constant values in the definitions of Fang and Zhao are
\[
 \max\{\alpha_*,\beta-\delta e^\beta\}
       =\beta-\delta e^\beta,\qquad
 \min\{\alpha_*,\delta e^0\}=\delta e^0.
\]
For $G^+$ the right half-line value is $\beta-\delta e^\beta-\alpha_*\gg0$. For $G^-$ the left half-line value is $\alpha_*-\delta e^0\gg0$. Reflecting $x$ in the second problem and translating the initial profiles if necessary gives the lower bounds required by Lemma~\ref{lem:wave-monostable-propagation}. In view of \eqref{eq:wave-interior-jacobian}, the lemma applies to both reactions. Restricting to integer times again gives $+\infty$ for both speeds of $Q_1$ at $\alpha_*$. Fang and Zhao allow infinite individual speeds and require their sum to be positive, as it is at both $\alpha_0$ and $\alpha_*$.

All hypotheses of \cite[Theorem~3.4]{FangZhao2015} are now
verified. It gives $c\in\mathbb R$ and a nondecreasing
$\Psi\in\mathcal C$ satisfying
\[
 Q_t\Psi(x)=\Psi(x+ct),\qquad
 \Psi(-\infty)=0,\qquad\Psi(+\infty)=\beta
 \quad\text{for }t\ge0,\ x\in\mathbb R.
\]
Define $U(\xi)=\Psi_1(-\xi)$ and
$V(\xi)=1-\Psi_2(-\xi)$. Reflection invariance of $L_1$
then gives the required mild solution $(U,V)(x-ct)$,
with the monotonicity and endpoint limits in
\eqref{eq:wave-endstates}.
\end{proof}

\subsection{Uniqueness and dependence on the competition coefficients}
Write $\mathcal D=\operatorname{diag}(d,1)$. Let $(U,V)$ be any monotone wave of speed $c$ with \eqref{eq:wave-endstates}, and put $Z=(U,1-V)$. The finite limits at both ends give uniform continuity. Since the time-one profile is a translate of $Z$, Lemma~\ref{lem:smooth} gives bounded spatial derivatives of all orders and
\begin{equation}\label{eq:profile-system}
 \mathcal D L_1Z-cZ'=F(Z)\quad\text{on }\R.
\end{equation}
Both components of $Z$ lie strictly between zero and one. In fact the positive kernel and \eqref{eq:linear-bounds} give $U,V>0$. The functions $1-u,1-v$ along the wave satisfy
\[
 (\partial_t+dL_1)(1-u)\ge-r(1-u),\qquad
 (\partial_t+L_1)(1-v)\ge-(1-v),
\]
so the nonzero data $1-U,1-V$ and positivity of $p_s$ give $1-U,1-V>0$. Put $G=-Z'\ge0$. Differentiating the symmetric second difference under the integral, justified by the bounded derivatives of $Z$ through order three, gives $\mathcal D L_1G-cG'=DF(Z)G$. If $G_i(\xi)=0$, then $G_i'(\xi)=0$ and $L_1G_i(\xi)<0$ since $G_i\ge0$ and $\int_\R G_i=1$ by \eqref{eq:wave-endstates}. But $(DF(Z)G)_i\ge0$ at such a point by cooperation. Thus $G\gg0$. Each $G_i$ is integrable and uniformly continuous because $Z''$ is bounded, so $G_i(\xi)\to0$ as $|\xi|\to\infty$.

For $a,b>1$, denote the reaction in \eqref{eq:wave-cooperative-reaction} by $F^{a,b}$. We compare two sets of coefficients keeping $s,d,r$ fixed.

\begin{lemma}\label{lem:slide}
Suppose $a_1\ge a_2>1$ and $1<b_1\le b_2$. For $j=1,2$ let $X_j$ be a decreasing wave profile for $F^{a_j,b_j}$ with end states $\beta,0$ and speed $c_j$. If $c_1\ge c_2$, then $c_1=c_2$, $a_1=a_2$, $b_1=b_2$ and $X_1$ is a translate of $X_2$.
\end{lemma}
\begin{proof}
Write $F=F^{a_2,b_2}$. For $h\in\R$ put $Y_h(\xi)=X_2(\xi-h)$ and $W=X_1-Y_h$. Subtract the profile equations \eqref{eq:profile-system}. Since $F^{a_1,b_1}\le F$ on $[0,1]^2$ and $(c_1-c_2)X_1'\le0$, we obtain
\begin{equation}\label{eq:slide-diff}
 \mathcal D L_1 W-c_2 W'\le F(X_1)-F(Y_h)\quad\text{on }\R.
\end{equation}
By \eqref{eq:wave-endpoint-jacobians} choose $p_-,p_+\gg0$ and $\lambda>0$ such that
$DF(y)p_-\le-3\lambda\beta$ near $\beta$ and $DF(y)p_+\le-3\lambda\beta$ near zero. Take the neighbourhoods to be boxes. Let $P:\R\to\R^2$ be a smooth interpolation between $p_-$ on $(-\infty,-1]$ and $p_+$ on $[1,\infty)$, with components bounded below by a positive constant. Since $P$ is constant on each tail, $L_1P(\xi)=O(|\xi|^{-\nu})$ as $|\xi|\to\infty$.

Choose $h_0$ sufficiently negative that $Y_{h_0}(0)\not\ge X_1(0)$. Choose $M>2$ large enough that for $h\ge h_0$, $Y_h$ lies in the box at $\beta$ on $\xi<-M$, and $X_1$ lies in the box at zero on $\xi>M$. Increase $M$ so that $|D_i L_1P_i|\le\lambda$ there. We claim that $W\le0$ on $[-M,M]$ implies $W\le0$ everywhere. Otherwise
\[
 \mu=\max_{i,\xi}W_i(\xi)/P_i(\xi)>0
\]
is attained at some $(i,\xi)$ with $|\xi|>M$, since $W\to0$ at both ends and $\inf_{\xi,i}P_i(\xi)>0$. At this point $W_i-\mu P_i$ has a global maximum of zero. Since $P_i$ is constant near $\xi$, $W_i'(\xi)=0$ and $D_iL_1W_i(\xi)\ge\mu D_iL_1P_i(\xi)\ge-\lambda\mu$. This bounds the left side of \eqref{eq:slide-diff} from below.

At the maximising point put $a^*=X_1(\xi)$ and $b^*=Y_h(\xi)$. On the left, replace $a^*$ by the componentwise maximum of $a^*,b^*$. On the right, replace $b^*$ by their componentwise minimum. Denote the resulting vectors by $u^*,v^*$, respectively. Both lie in the box at $\beta$ on the left and in the box at zero on the right. The replacements leave component $i$ unchanged, so cooperation gives $F_i(a^*)-F_i(b^*)\le F_i(u^*)-F_i(v^*)$. Since $0\le u^*-v^*\le\mu P(\xi)$ with equality in component $i$ in the upper bound, integrating row $i$ of $DF$ along the segment from $v^*$ to $u^*$ bounds the reaction difference by $-3\lambda\mu$. This contradicts \eqref{eq:slide-diff}.

As $h\to\infty$, $Y_h\to\beta$ uniformly on $[-M,M]$, where $X_1\ll\beta$. Hence $\{h:X_1\le Y_h\text{ on }\R\}$ is nonempty. It is closed by continuity and excludes $h\le h_0$ by the choice of $h_0$ and monotonicity in $h$. At its least element $h_*$ there is contact on $[-M,M]$, since a positive minimum gap there would allow a smaller shift. In the touching component, $W_i=0$, $W_i'=0$ and $F_i(X_1)-F_i(Y_{h_*})\le0$. By \eqref{eq:slide-diff}, $L_1W_i\le0$ there. As $W_i\le0$ everywhere, the integral formula forces $W_i\equiv0$. The strict off-diagonal derivative of $F_i$ in $(0,1)^2$ then forces the other component to agree everywhere. Substituting $X_1=Y_{h_*}$ gives
\[
 0=F^{a_1,b_1}(X_1)-F^{a_2,b_2}(X_1)+(c_1-c_2)X_1'.
\]
Both terms are nonpositive. Since $X_1'\ll0$ and $X_1$ lies in the open square, equality requires $c_1=c_2$, $a_1=a_2$ and $b_1=b_2$.
\end{proof}

\subsection{The two ends of the wave}
We determine the two coefficients in \eqref{eq:wave-tails} by testing the rescaled wave equation on the positive half-line.

\begin{lemma}\label{lem:wave-tail}
Every monotone wave satisfies \eqref{eq:wave-tails}.
\end{lemma}
\begin{proof}
Take either $W(x)=Z(x)$ or $W(x)=\beta-Z(-x)$. In both cases $W$ decreases from $\beta$ to zero and satisfies
\[
 \mathcal D L_1 W-\widehat c W'=\mathcal F(W)\quad\text{on }\R,
\]
where $(\widehat c,\mathcal F)=(c,F)$ or $(-c,-F(\beta-\,\cdot\,))$, respectively. Put $J=D\mathcal F(0)$, which equals $DF(0)$ or $DF(\beta)$. By the triangular matrices in \eqref{eq:wave-endpoint-jacobians}, there is a row vector $l\gg0$ with $lJ\ll0$, for instance $l=-\beta^{\mathsf T}J^{-1}$. Thus $-l\mathcal F(W)\ge\lambda_0 |W|$ for small $W\ge0$ and some $\lambda_0>0$.

Write $W_R(y)=W(Ry)$ and $S(R)=\max_i W_i(R)$ for $R>0$. Testing the rescaled equation with a nonnegative smooth function $\varphi$ compactly supported in $(1/2,1)$ of integral one gives
\begin{equation}\label{eq:wave-rescale}
 \int\mathcal F(W_R)\varphi
 = R^{-\nu}\mathcal D\int W_R L_1\varphi
   +\widehat c R^{-1}\int W_R\varphi' .
\end{equation}
The integrals are over $\R$. Symmetric truncation and the second difference formula allow us to transfer $L_1$ to $\varphi$, with $L_1\varphi\in L^1(\R)$. On the support of $\varphi$, $S(R)\le |W_R|\le S(R/2)$ in the maximum norm. Since $S(R/2)\to0$, multiplying \eqref{eq:wave-rescale} by $-l$ bounds the left side from below by $\lambda_0S(R)$ for large $R$. The integrals against $L_1\varphi$ and $\varphi'$ are bounded by $\|L_1\varphi\|_1$ and $S(R/2)\|\varphi'\|_1$, respectively. Hence
\[
 S(R)\le C_{40} R^{-\nu}+C_{41}R^{-1}S(R/2)
 \quad\text{for all sufficiently large }R.
\]
Applying the inequality at $R/2$ and using $S(R/4)\le1$ gives $S(R)=O(R^{-\nu}+R^{-1-\nu}+R^{-2})=O(R^{-\nu})$, since $\nu<2$.

Now take $\varphi\in C_c^\infty((0,\infty))$ in \eqref{eq:wave-rescale}. On its support $W_R=O(R^{-\nu})$ uniformly, since $\inf\supp\varphi>0$ for $\varphi\ne0$. After multiplication by $R^\nu$ the drift term is $O(R^{-1})$, and $\mathcal F(W_R)-JW_R=O(|W_R|^2)$ contributes $O(R^{-\nu})$. Since $W_R\to\beta\mathbf1_{(-\infty,0)}$ almost everywhere and $L_1\varphi\in L^1(\R)$, dominated convergence gives
\[
 J\int R^\nu W_R\varphi\ \to\
 \mathcal D\beta\int_{-\infty}^0 L_1\varphi(y)\,dy
 =-b_s\mathcal D\beta\int_0^\infty y^{-\nu}\varphi(y)\,dy .
\]
For $y>0$ we used $\int_{-\infty}^0(y-x)^{-1-\nu}\,dx=y^{-\nu}/\nu$. Thus $R^\nu W(Ry)$ converges in distributions on $(0,\infty)$ to $-b_s J^{-1}\mathcal D\beta\,y^{-\nu}$. By monotonicity, the average of each component against a smooth probability density supported in $(1-\varepsilon,1)$ bounds its value at $y=1$ from above. A density supported in $(1,1+\varepsilon)$ gives a lower bound. Letting $R\to\infty$ and then $\varepsilon\downarrow0$ gives the value of the continuous limit at $y=1$. Substituting $J=DF(0)$ and $J=DF(\beta)$ in turn gives $B^+$ and $B^-$ in \eqref{eq:tail-vectors}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:wave}]
Lemma~\ref{lem:exist-wave} gives existence, and the argument following \eqref{eq:profile-system} gives $U'<0<V'$. For equal parameters, apply Lemma~\ref{lem:slide} with the larger speed first to obtain equality of speeds and agreement of profiles up to translation. If $a_1\ge a_2$ and $b_1\le b_2$ with at least one strict inequality, the lemma excludes $c_1\ge c_2$. Hence $c_1<c_2$. Lemma~\ref{lem:wave-tail} gives \eqref{eq:wave-tails}.

For $d=r=1$ and $a=b$, reflection and interchange of species give a monotone wave of speed $-c$. Uniqueness gives $c=0$. In the stationary equations, multiplying the entire first equation by $r$ produces precisely the system with $d=r$ and the same $a=b$. Its speed is thus zero as well. Varying $b$ at fixed $a$ proves the sign assertion.
\end{proof}

\subsection{Planar comparison}\label{sec:geometry}

For an integer $j\ge1$, write $p_s^{(j)}$ for the kernel in
Lemma~\ref{lem:semigroup} in dimension $j$, and let
$P_D^{(j)}(t)$ be convolution with $p_s^{(j)}(Dt,\cdot)$.

\begin{lemma}\label{lem:planar-mild-reduction}
Let $e\in\mathbb S^{n-1}$ and let $\Phi:\R\to\R$ be bounded and continuous. In this lemma only, write $F(x)=\Phi(x\cdot e)$ for $x\in\R^n$. Then
\begin{equation}\label{eq:planar-mild-reduction}
P_D^{(n)}(t)F(x)
=\bigl[P_D^{(1)}(t)\Phi\bigr](x\cdot e)
\quad\text{for }D,t>0,\ x\in\mathbb R^n.
\end{equation}
Consequently, the lift
$(U(x\cdot e-ct),V(x\cdot e-ct))$ of the wave in
Theorem~\ref{thm:wave} is a mild solution of
\eqref{eq:system} in $\mathbb R^n$.
\end{lemma}

\begin{proof}
The characteristic function of $p_s^{(n)}(t,\cdot)$ at the vector
$\zeta e$ is $\exp(-t|\zeta|^{2s})$. Uniqueness of characteristic
functions therefore identifies its marginal in the direction $e$
with $p_s^{(1)}(t,\cdot)$. Fubini's theorem applies because $\Phi$
is bounded and the kernel has mass one, and gives
\eqref{eq:planar-mild-reduction}. Applying this identity to each
initial term and each reaction term in the one-dimensional mild
formulation gives the claimed solution in $\mathbb R^n$.
\end{proof}

We use the normalised wave of Theorem~\ref{thm:wave}. Its endpoint limits are given by \eqref{eq:wave-endstates}.
For $R_0\in\mathbb R$, define
\begin{equation}\label{eq:radial-wave-pair}
\overline u(t,x)=U(|x|-R_0-ct),
\qquad
\underline v(t,x)=V(|x|-R_0-ct)
\quad\text{for }t\ge0,\ x\in\mathbb R^n.
\end{equation}

\begin{proposition}\label{prop:resident-upper-speed}
Let $u_0,v_0\in\BUC(\mathbb R^n)$ take values in $[0,1]$ and satisfy
\begin{equation}\label{eq:resident-initial-domination}
u_0(x)\le U(|x|-R_0),
\qquad
v_0(x)\ge V(|x|-R_0)
\quad\text{for }x\in\mathbb R^n.
\end{equation}
Then the solution of \eqref{eq:system} satisfies
\begin{equation}\label{eq:resident-radial-bound}
u(t,x)\le\overline u(t,x),
\qquad
v(t,x)\ge\underline v(t,x)
\quad\text{for }t\ge0,\ x\in\mathbb R^n.
\end{equation}
In particular, for every $\varepsilon>0$,
\begin{equation}\label{eq:resident-upper-speed}
\lim_{t\to\infty}\sup_{|x|\ge(c+\varepsilon)t}
\bigl(u(t,x)+|v(t,x)-1|\bigr)=0.
\end{equation}
\end{proposition}

\begin{proof}
Fix $e\in\mathbb S^{n-1}$. By Lemma~\ref{lem:planar-mild-reduction},
$(U(x\cdot e-R_0-ct),V(x\cdot e-R_0-ct))$ is a solution of
\eqref{eq:system}. Since $x\cdot e\le|x|$, monotonicity and
\eqref{eq:resident-initial-domination} give
\[
u_0(x)\le U(x\cdot e-R_0),\qquad v_0(x)\ge V(x\cdot e-R_0)
\quad\text{for }x\in\R^n.
\]
For each $e$, Lemma~\ref{lem:competitive-comparison} gives $u(t,x)\le U(x\cdot e-R_0-ct)$ and $v(t,x)\ge V(x\cdot e-R_0-ct)$. Taking $e=x/|x|$ at $x\ne0$ and any unit vector at $x=0$ gives \eqref{eq:resident-radial-bound}.

For $|x|\ge(c+\varepsilon)t$, the argument of each profile in
\eqref{eq:radial-wave-pair} is at least $\varepsilon t-R_0$.
The limits \eqref{eq:wave-endstates}, together with
$0\le u,v\le1$ and \eqref{eq:resident-radial-bound}, now imply
\eqref{eq:resident-upper-speed}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:resident}\,\textup{(i)}]
Suppose $c\le0$. We first obtain a comparison at time one, allowing $u_0$ to attain one. By \eqref{eq:linear-bounds} and positivity of the kernel,
\[
 v(1,x)\ge e^{-b},\qquad
 1-u(1,x)\ge e^{-r}P_d(1)(1-u_0)(x)>0\quad\text{for }x\in\R^n .
\]
The second bound follows from $(\partial_t+dL)(1-u)\ge-r(1-u)$. Since $(\partial_t+L)(1-v)\le bu$ and $1-v_0=0$, we may bound $u(\tau,\cdot)$ by $e^{r\tau}P_d(\tau)u_0$ in the integral for $1-v$. Using $P_1(1-\tau)P_d(\tau)=P_1(1-\tau+d\tau)$ gives
\[
 0\le 1-v(1,x)\le b\int_0^1 e^{r\tau}
 P_1(1-\tau+d\tau)u_0(x)\,d\tau \quad\text{for }x\in\R^n.
\]
For $0\le\tau\le1$, $1-\tau+d\tau$ lies in $[\min\{1,d\},\max\{1,d\}]$. By \eqref{eq:stable-kernel-bounds} and compact support of $u_0$, the integrand is $O(|x|^{-m})$ uniformly in $\tau$. The same decay holds for $u(1,x)$ by \eqref{eq:linear-bounds}. Since $m>\nu$ and $B^+\gg0$ componentwise by \eqref{eq:tail-vectors}, \eqref{eq:wave-tails} gives $z(1,x)\le Z(|x|)$ outside a fixed ball. On the closed ball both components of $z(1,\cdot)$ have maxima strictly less than one. By $Z(-\infty)=\beta$ and monotonicity, we can choose $R_0>0$ so that
\[
 z(1,x)\le Z(|x|-R_0)\quad\text{for all }x\in\R^n .
\]

Let $Y$ solve $Y_t+\mathcal D LY=F(Y)$ on $\R^n$ with $Y(0,x)=Z(|x|-R_0)$, where $F$ is given by \eqref{eq:wave-cooperative-reaction}. By Lemma~\ref{lem:competitive-comparison}, Proposition~\ref{prop:resident-upper-speed} and $c\le0$,
\begin{equation}\label{eq:monotone-envelope}
 0\le z(1+t,x)\le Y(t,x)\le Z(|x|-R_0-ct)\le Y(0,x)
 \quad\text{for }t\ge0,\ x\in\R^n .
\end{equation}
Compare $Y(h,\cdot)\le Y(0,\cdot)$ in \eqref{eq:monotone-envelope} and evolve for time $t$ to get $Y(t+h,\cdot)\le Y(t,\cdot)$ for $h,t\ge0$. Thus $W(x)=\lim_{t\to\infty}Y(t,x)$ exists pointwise. By Lemma~\ref{lem:compactness} in the original variables, any sequence of time translates tending to infinity has a locally uniformly convergent subsequence. Its limit at every fixed time equals $W$ by monotonicity. Hence $W$ is stationary and classical by Lemma~\ref{lem:smooth}, and $Y(t,\cdot)\to W$ locally uniformly. Since $0\le Y(t,x)-W(x)\le Z(|x|-R_0)\to0$ as $|x|\to\infty$ uniformly in $t$, convergence is uniform on $\R^n$.

When $c<0$, \eqref{eq:monotone-envelope} gives $W=0$ directly. Let $c=0$ and fix $e\in\mathbb S^{n-1}$. For $h\in\R$ set $T_h(x)=Z(x\cdot e-h)$. By Lemma~\ref{lem:planar-mild-reduction}, $T_h$ is stationary, and $W\le T_{R_0}$. We show that $W\le T_h$ for every $h$.

Choose $p_+\gg0$ and $\lambda>0$ with $DF(y)p_+\le-2\lambda\beta$ on a box $[0,\epsilon\beta]$ for some $\epsilon>0$, using \eqref{eq:wave-endpoint-jacobians}. Take $M$ such that $W(x)$ lies in this box for $|x|>M$. If $W\le T_h$ on $\overline B_M$ but the inequality fails elsewhere, then
\[
 \mu=\max_{i,x}\frac{W_i(x)-T_{h,i}(x)}{p_{+,i}}>0
\]
is attained at some $|x|>M$, because $W$ vanishes at infinity. At this maximum $L(W_i-T_{h,i})\ge0$. Put $Y_*=\min\{W(x),T_h(x)\}$ componentwise. In the touching component $Y_{*,i}=T_{h,i}(x)$, so cooperation and the mean value formula give
\[
 F_i(W(x))-F_i(T_h(x))
 \le F_i(W(x))-F_i(Y_*)\le-2\lambda\mu .
\]
Indeed $0\le W(x)-Y_*\le\mu p_+$ with equality in component $i$, and $[Y_*,W(x)]\subset[0,\epsilon\beta]$. The stationary equations would give $0\le D_iL(W_i-T_{h,i})(x)\le-2\lambda\mu<0$.

If $W\not\equiv0$, the set $\{h\in\R:W\le T_h\text{ on }\R^n\}$ contains $R_0$, is closed and is bounded below because $T_h(x)\to0$ at each fixed $x$ as $h\to-\infty$. Let $h_*$ be its minimum. A strictly positive gap in both components on $\overline B_M$ would persist for a slightly smaller shift, which would then give global order by the preceding comparison. At a point of contact in component $i$, cooperation gives $F_i(W)-F_i(T_{h_*})\le0$. The fractional Laplacian of $W_i-T_{h_*,i}$ there is strictly positive unless $W_i=T_{h_*,i}$ on $\R^n$. Yet $W_i(-te)\to0$ and $T_{h_*,i}(-te)\to1$ as $t\to\infty$. The stationary equations therefore force $W\equiv0$.

In both cases $z(t,\cdot)\to0$ uniformly by \eqref{eq:monotone-envelope}. Choose $p_+\gg0$ with $DF(0)p_+\ll0$ by \eqref{eq:wave-endpoint-jacobians}. For small $\delta,\gamma>0$ we have $\delta p_+\le\beta$ and $F(\eta p_+)\le-\gamma\eta p_+$ for $0\le\eta\le\delta$. Take $t_0$ with $z(t_0,\cdot)\le\delta p_+$. The spatially constant supersolution $\delta e^{-\gamma(t-t_0)}p_+$ bounds $z$ above for $t\ge t_0$. Increasing $C_{1}$ to cover $[0,t_0]$ gives \eqref{eq:resident-ext}.
\end{proof}

We next construct radial comparisons for positive wave speeds.

\subsection{Radial and planar profiles}
Here and below $L_n$ denotes \eqref{eq:operator} in dimension $n$. With $e_1=(1,0,\ldots,0)$ and a scalar profile $\Phi\in C_b^2(\R)$, set
\begin{equation}\label{eq:radial-defect-definition}
 \mathcal E^\Phi_R(x)=L_n[\Phi(|\cdot|-R)](x)-L_1\Phi(|x|-R)
 \quad\text{for }R\ge2,\quad x\ne0 .
\end{equation}
We need an upper bound for \eqref{eq:radial-defect-definition} on $|x|\ge R/8$ and a lower bound on each annulus of fixed width about $|x|=R$.

\begin{lemma}\label{lem:radial-defect-bound}
Suppose $\Phi\in C_b^2(\R)$, $\Phi(-\infty)=1$, $\Phi(+\infty)=0$ and $\Phi'<0$ on $\R$. Then $\mathcal E^\Phi_R(x)\ge0$ for $R\ge2$ and $x\ne0$. For some $C_{42}>0$ depending on $n,s,\Phi$,
\begin{equation}\label{eq:radial-defect-bound}
 \mathcal E^\Phi_R(x)\le C_{42}\omega(R)
 \quad\text{for }R\ge 16,\quad |x|\ge R/8.
\end{equation}
For each $A>0$ there exist $\kappa_A>0$ and $R_A>2A+2$ such that
\begin{equation}\label{eq:strict-defect}
 \mathcal E^\Phi_R(x)\ge\kappa_A\omega(R)
 \quad\text{for }R\ge R_A,\quad \big||x|-R\big|\le A .
\end{equation}
If $n=1$, then $R^\nu\mathcal E^\Phi_R(R+\xi)\to b_s2^{-\nu}$ as $R\to\infty$, uniformly for $|\xi|\le A$.
\end{lemma}
\begin{proof}
By the marginal identity \eqref{eq:planar-mild-reduction}, $L_n f(x)=L_1\Phi(x\cdot e)$ for $f(y)=\Phi(y\cdot e)$ and $|e|=1$. More explicitly, the symmetric second difference of the function $y\mapsto\Phi(y\cdot e)$ can be integrated first in the orthogonal directions, since the singularity is bounded by a multiple of $|y|^{2-n-\nu}$ near zero. Rotation reduces the calculation to $x=\varrho e_1$, $\varrho>0$. Put $\xi=\varrho-R$ and $\Delta(y)=|\varrho e_1+y|-\varrho-y_1$. Convexity gives $\Delta\ge0$, so
\begin{equation}\label{eq:radial-integral}
 \mathcal E^\Phi_R(x)=c_{n,s}\int_{\R^n}
 \frac{\Phi(\xi+y_1)-\Phi(\xi+y_1+\Delta(y))}{|y|^{n+\nu}}\,dy\ge0 .
\end{equation}
On $|y|\le\varrho/2$, writing $y=(y_1,y')$, we have
\[
 \Delta(y)=\frac{|y'|^2}{|\varrho e_1+y|+\varrho+y_1}\le |y|^2/\varrho .
\]
For $n=1$ the numerator in \eqref{eq:radial-integral} vanishes when $y\ge-\varrho$. The remaining integral is $O(\varrho^{-\nu})$, giving \eqref{eq:radial-defect-bound}. For $\varrho=R+\xi>0$, the substitution $y=-\varrho-Rz$ on $y<-\varrho$ gives
\[
 R^\nu\mathcal E^\Phi_R(R+\xi)
 =c_{1,s}\int_0^\infty
 \frac{\Phi(-R(z+1))-\Phi(R(z-1))}{(1+z+\xi/R)^{1+\nu}}\,dz .
\]
The numerator converges to $\mathbf1_{(1,\infty)}(z)$ almost everywhere and is bounded by one. For $|\xi|\le A$ the ratio of the denominator to $(1+z)^{1+\nu}$ tends to one uniformly for $z\ge0$. Hence the limit is $c_{1,s}\int_1^\infty(1+z)^{-1-\nu}\,dz=b_s2^{-\nu}>0$ uniformly in $\xi$, proving \eqref{eq:strict-defect} for $n=1$.

Let $n\ge2$, $\varrho\ge R/8$ and $\varrho\ge4$. On $|y|\le1$, boundedness of $\Phi'$ gives a contribution at most $C_{43}/\varrho$. For a dyadic shell $h<|y|\le2h$, $1\le h\le\varrho/4$, replace $\Delta$ by $4h^2/\varrho$ to increase the numerator. The identity
\[
 \int_{\R}(\Phi(z)-\Phi(z+\eta))\,dz=\eta
 \quad\text{for }\eta>0
\]
follows by integrating $-\Phi'$ and using Tonelli's theorem. The integral in $y_1$ of the enlarged numerator is $4h^2/\varrho$, the transverse volume is $O(h^{n-1})$, and the kernel is at most $h^{-n-\nu}$. Thus the shell contributes at most $C_{44}h^{1-\nu}/\varrho$. The region $|y|>\varrho/4$ contributes at most $C_{45}\varrho^{-\nu}$. Summing over dyadic $h$ gives bounds of order $\varrho^{-\nu}$, $\varrho^{-1}\log\varrho$ and $\varrho^{-1}$ for $\nu<1$, $\nu=1$ and $\nu>1$, respectively. Since $\varrho\ge R/8$, this gives \eqref{eq:radial-defect-bound} after enlarging the constant for bounded radii.

For the lower bound take $|\xi|\le A$. If $\nu<1$, restrict to $-3R\le y_1\le-5R/2$, $|y'|\le R$. For large $R$ the first argument is at most $-R$ and the second is at least $R/4$. The numerator is at least $1/2$ and the integral is bounded below by a positive multiple of $R^{-\nu}$. If $\nu\ge1$, use $|y_1|\le1$ and $2\le h=|y'|\le\sqrt R/4$. The formula for $\Delta$ gives $h^2/(4R)\le\Delta\le1$ for large $R$. Since $-\Phi'$ has a positive minimum on $[-A-2,A+2]$, polar integration in $y'$ gives a lower bound
\[
 \frac{C_{46}}{R}\int_2^{\sqrt R/4} h^{-\nu}\,dh
\]
where $C_{46}>0$ is independent of $R$ and $\xi$ for $|\xi|\le A$. For $\nu=1$ the integral equals $\tfrac12\log R-\log8$. For $\nu>1$ it is bounded below by $\int_2^3 h^{-\nu}\,dh$ for large $R$. These bounds yield \eqref{eq:strict-defect}.
\end{proof}

For the lower comparison we modify the wave near the origin. Choose a smooth nondecreasing function $\chi:[0,\infty)\to[0,1]$ equal to zero on $[0,1/4]$ and to one on $[1/2,\infty)$. Write
\begin{equation}\label{eq:flat}
 A_R(x)=Z(|x|-R),\quad \chi_R(x)=\chi(|x|/R),\quad
 B_R^*(x)=\beta+\chi_R(x)(A_R(x)-\beta)
 \quad\text{for }R\ge2 .
\end{equation}
Thus $B_R^*(x)=\beta$ for $|x|\le R/4$ and $B_R^*(x)=A_R(x)$ for $|x|\ge R/2$. For a radial family $W_R$ and $v_*\in\R$ define
\[
 \mathcal R(W_R,v_*)=v_*\,\partial_R W_R+\mathcal D L_nW_R-F(W_R).
\]
If $W(t,x)=W_{R(t)}(x)$, then $\mathcal R(W_{R(t)},R'(t))=W_t+\mathcal D L_nW-F(W)$ wherever these terms are defined.

\begin{lemma}\label{lem:flat}
For all sufficiently large $R$,
\begin{equation}\label{eq:flat-res}
 \|\mathcal R(B_R^*,c)\|_\infty\le C_{47}\omega(R),\qquad
 \partial_R B_R^*\ge0 .
\end{equation}
For $x\ne0$, $\mathcal R(A_R,c)_i=D_i\mathcal E^{Z_i}_R(x)$.
\end{lemma}
\begin{proof}
By \eqref{eq:profile-system} and \eqref{eq:radial-defect-definition}, $\mathcal R(A_R,c)_i=D_i\mathcal E_R^{Z_i}$ off the origin. Differentiating \eqref{eq:flat} gives $\partial_R B_R^*=\chi_R\partial_R A_R+(\partial_R\chi_R)(A_R-\beta)\ge0$, since $\partial_R A_R\ge0$, $\partial_R\chi_R\le0$ and $A_R\le\beta$. For $|x|\le R/8$, $B_R^*=\beta$ on $B_{R/8}(x)$, so $\partial_R B_R^*(x)=F(B_R^*(x))=0$. The integral over the complement of $B_{R/8}(x)$ is bounded by $C_{48}R^{-\nu}$.

For $|x|\ge R/8$ expand \eqref{eq:flat}. By \eqref{eq:radial-defect-bound}, $\chi_R\mathcal R(A_R,c)=O(\omega(R))$. The terms $\chi_R F(A_R)-F(B_R^*)$ and $c(\partial_R\chi_R)(A_R-\beta)$ vanish on $|x|\ge R/2$. On $|x|\le R/2$ their sum is bounded in norm by $C_{49}R^{-\nu}$, since \eqref{eq:wave-tails} gives $|A_R-\beta|\le C_{50}R^{-\nu}$, $F(\beta)=0$ and $|\partial_R\chi_R|\le C_{51}/R$. By scaling, $(A_R-\beta)L_n\chi_R=O(R^{-\nu})$. Before multiplication by $\mathcal D$, the remaining term from $L_n[\chi_R(A_R-\beta)]$ is bounded in norm by
\[
 c_{n,s}\int_{\R^n}\frac{|\chi_R(x+h)-\chi_R(x)|\,|A_R(x+h)-A_R(x)|}{|h|^{n+\nu}}\,dh .
\]
The part $|h|\ge R/8$ is $O(R^{-\nu})$ by boundedness. If $|h|<R/8$ and the cutoff difference is nonzero, both radii are at most $5R/8$. For $0\le r_0\le3R/4$, \eqref{eq:wave-tails} gives $|Z(r_0-R)-\beta|=O(R^{-\nu})$. Taylor's formula with forward step $R^{-\nu/2}$ and bounded $Z''$ therefore gives $|Z'(r_0-R)|=O(R^{-\nu/2})$ for $0\le r_0\le5R/8$. Using $|\chi_R(x+h)-\chi_R(x)|\le\|\chi'\|_\infty |h|/R$, we bound the part $|h|<1$ by $C_{52}R^{-1-\nu/2}\int_0^1 r_0^{1-\nu}\,dr_0=O(R^{-\nu})$ since $\nu<2$.
For $1\le |h|<R/8$ use $|A_R(x+h)-A_R(x)|\le C_{53}R^{-\nu}$ and integrability of the kernel. This proves \eqref{eq:flat-res} uniformly, including in dimension one.
\end{proof}

\subsection{Upper and lower comparisons at positive speed}
Assume $c>0$. By \eqref{eq:wave-endpoint-jacobians}, choose a smooth function $P:\R\to\R^2$, constant equal to $p_-\gg0$ for $\xi\le-1$ and $p_+\gg0$ for $\xi\ge1$, such that
\[
 DF(\beta)p_-\ll0,\qquad DF(0)p_+\ll0,\qquad
 p_*=\inf_{i,\xi}P_i(\xi)>0 .
\]
Set $P_R(x)=P(|x|-R)$. Let $R$ and $q_*>0$ depend differentiably on time, with $R'=v_*$ and $q_*'=\dot q_*$. For $W_R=A_R$ or $W_R=B_R^*$ put
\[
 \mathcal L_\pm =
 v_*\,\partial_R P_R+\mathcal D L_n P_R+
 \frac{\dot q_*}{q_*}P_R-
 \int_0^1 DF(W_R\pm h q_*P_R)P_R\,dh .
\]
Use the polynomial \eqref{eq:wave-cooperative-reaction} on all of $\R^2$. Integrating $DF$ along the segment from $W_R$ to $W_R\pm q_*P_R$ gives the residual of $W_R\pm q_*P_R$ at each point where $L_nW_R$ is defined,
\begin{equation}\label{eq:perturb}
 \mathcal R(W_R,c)+(v_*-c)\partial_R W_R\ \pm q_* \mathcal L_\pm .
\end{equation}

There are $\lambda>0$, $q_{\max}>0$, $A_0>2$ and $C_{54}\ge1$ such that, for large $R$, $0<q_*\le q_{\max}$, $|\dot q_*|\le\lambda q_*$ and $|v_*-c|\le c/2$,
\begin{equation}\label{eq:end}
 |\mathcal L_{\pm,i}|\le C_{54}\quad\text{everywhere},\qquad
 \mathcal L_{\pm,i}\ge\lambda\quad\text{if }\big||x|-R\big|\ge A_0 .
\end{equation}
The uniform $C_b^2$ bound on $P_R$ gives a uniform bound on $L_nP_R$. For $\big||x|-R\big|>1$, $\partial_RP_R(x)=0$ and $P_R$ is constant on the ball of radius $\big||x|-R\big|-1$ about $x$. Hence $|L_nP_R(x)|\le C_{55}(\big||x|-R\big|-1)^{-\nu}$. Choose $\lambda>0$ so that each entry of $-DF(\beta)p_-$ and $-DF(0)p_+$ exceeds $4\lambda(1+\|P\|_\infty)$. Both choices of $W_R$ approach $\beta$ uniformly for $|x|-R\le-A_0$ and zero uniformly for $|x|-R\ge A_0$ as $A_0\to\infty$. Taking $A_0$ large and then $q_{\max}$ small makes $|\mathcal D L_nP_R|\le\lambda$ and each component of the negative integral in $\mathcal L_\pm$ at least $3\lambda(1+\|P\|_\infty)$ on these two regions. Since $|\dot q_*|/q_*\le\lambda$, this proves \eqref{eq:end}.

\begin{lemma}\label{lem:radial-barriers}
There exist $K,L_0,k,\varepsilon_0,J_0,\lambda_0>0$, $R_*>2$ and $\bar q>0$ such that the following assertions hold for every $R_-(0),R_+(0)\ge R_*$ and $0<q_b\le\bar q$. For $t\ge0$ define
\begin{equation}\label{eq:radii-ode}
 \begin{aligned}
 R_-'&=c-L_0\omega(R_-),& q_-&=K\omega(R_-),\\
 R_+'&=c-k\omega(R_+)+J_0 q_b e^{-\lambda_0 t},&
 q_+&=\varepsilon_0\omega(R_+)+q_b e^{-\lambda_0 t}.
 \end{aligned}
\end{equation}
Then $c/2\le R_\pm'\le3c/2$ for $t\ge0$. The functions
\begin{equation}\label{eq:two-comparisons}
 \underline z=B_{R_-}^*-q_- P_{R_-},\qquad
 \overline z=A_{R_+}+q_+ P_{R_+}
\end{equation}
satisfy $\partial_t\underline z+\mathcal D L_n\underline z-F(\underline z)\ll0$ on $\R^n$ and $\partial_t\overline z+\mathcal D L_n\overline z-F(\overline z)\gg0$ on $\R^n\setminus\{0\}$ for $t\ge0$.
\end{lemma}

\begin{proof}
For $A>0$ set $g_A=\min_{i,|\xi|\le A}(-Z_i'(\xi))>0$ by Theorem~\ref{thm:wave}. Choose $K\lambda>C_{47}$ and then $L_0g_{A_0}>C_{47}+K C_{54}$. If $\big||x|-R_-\big|\ge A_0$, the term $-L_0\omega(R_-)\partial_R B_{R_-}^*$ is nonpositive by \eqref{eq:flat-res}. Thus \eqref{eq:perturb} and \eqref{eq:end} bound each residual component of $\underline z$ above by $(C_{47}-K\lambda)\omega(R_-)<0$. If $\big||x|-R_-\big|\le A_0$ and $R_->2A_0$, then $B_{R_-}^*=A_{R_-}$ there. The upper bound becomes $(C_{47}-L_0g_{A_0}+K C_{54})\omega(R_-)<0$.

For $\overline z$, choose $A\ge A_0$ so large that $|Z_i'(\xi)|\le\lambda/2$ for $|\xi|\ge A$, using $Z'(\pm\infty)=0$. By Lemmas~\ref{lem:radial-defect-bound} and~\ref{lem:flat}, we may take $d_A=\min_{i=1,2}D_i\kappa_A^{(i)}>0$, where $\kappa_A^{(i)}$ is the constant in \eqref{eq:strict-defect} for $\Phi=Z_i$. Then $\mathcal R(A_R,c)_i\ge d_A\omega(R)$ for $\big||x|-R\big|\le A$ and large $R$. Choose $k=\varepsilon_0>0$ small and $J_0>0$ large so that
\[
 k(\|Z'\|_\infty+C_{54})<d_A,\qquad
 J_0g_A>C_{54},
\]
On $\big||x|-R_+\big|\le A$ we have $\partial_R A_{R_+,i}\ge g_A$. Thus \eqref{eq:perturb} bounds the residual of $\overline z$ below in each component by
\[
 [d_A-k(\|Z'\|_\infty+C_{54})]\omega(R_+)
 +(J_0g_A-C_{54})q_b e^{-\lambda_0t}>0 .
\]
For $x\ne0$ and $\big||x|-R_+\big|>A$, Lemma~\ref{lem:radial-defect-bound} gives $\mathcal R(A_{R_+},c)\ge0$. The speed correction is at least $-k(\lambda/2)\omega(R_+)$ in each component, and \eqref{eq:end} gives $q_+\mathcal L_{+,i}\ge\lambda q_+\ge\lambda k\omega(R_+)$. The residual is therefore strictly positive.

To justify \eqref{eq:end}, take $0<\lambda_0\le\lambda$. Since $\omega(R)\to0$ as $R\to\infty$, we can choose $\bar q$ small and $R_*$ large so that \eqref{eq:radii-ode} gives $|R_\pm'-c|\le c/2$ and $0<q_\pm\le q_{\max}$ whenever $R_\pm\ge R_*$ and $0<q_b\le\bar q$. The radii remain above $R_*$ and grow at bounded speed, so they exist for all $t\ge0$. Increase $R_*$ until $(3c/2)|\omega'(R)|\le\lambda\omega(R)$ for $R\ge R_*$. Differentiating $q_\pm$ in \eqref{eq:radii-ode} now gives $|q_\pm'|\le\lambda q_\pm$.
\end{proof}

\begin{lemma}\label{lem:contact}
Let $z$ solve $z_t+\mathcal D L_nz=F(z)$ with values in $[0,\beta]$. If $\underline z(0,x)\ll z(0,x)$ for all $x\in\R^n$, then $\underline z(t,x)\ll z(t,x)$ for every $t>0$ and $x\in\R^n$. If $z(0,x)\to0$ as $|x|\to\infty$ and $z(0,x)\ll\overline z(0,x)$ for all $x$, then $z(t,x)\ll\overline z(t,x)$ for every $t>0$ and $x\in\R^n$. Either comparison holds with its centre translated to any $x_0\in\R^n$.
\end{lemma}
\begin{proof}
Fix $T>0$. On $[0,T]$ each $R_\pm$ is bounded and each $q_\pm p_*$ has a positive minimum. Since $Z(+\infty)=0$, $\underline z$ is strictly negative in both components outside a fixed ball, whereas $z\ge0$. For the upper comparison, $z(0,x)\to0$ at infinity. The mild formula preserves the space of continuous functions vanishing at infinity, since convolution preserves this space and $F(0)=0$. Continuity in the supremum norm on $[0,T]$ makes the decay uniform in time. Thus $z_i(t,x)<q_+(t)p_*\le\overline z_i(t,x)$ outside a sufficiently large ball. In either comparison a first contact must occur in a compact ball at a positive time.

For the upper comparison first exclude $x=0$. The function $P_{R_+}$ is constant near zero. In any two opposite unit directions the one-sided derivatives of $A_{R_+,i}$ at zero both equal $Z_i'(-R_+)<0$. Since $z_i$ is differentiable at positive times by Lemma~\ref{lem:smooth}, the two corresponding derivatives of $\overline z_i-z_i$ have negative sum, precluding a minimum there. At a first contact in component $i$ put $H_i^*=z_i-\underline z_i$ for the lower comparison or $H_i^*=\overline z_i-z_i$ for the upper one. At that point $H_i^*=0$, $\partial_t H_i^*\le0$ and $L_nH_i^*\le0$ by the spatial minimum property.

At contact the common $i$th component belongs to $[0,1]$. With this component fixed, $F_i$ is affine in the other variable with slope $ra z_1$ if $i=1$ and $b(1-z_2)$ if $i=2$. Both slopes are nonnegative for the corresponding common value, even if the other value in \eqref{eq:two-comparisons} lies outside $[0,1]$. By Lemma~\ref{lem:radial-barriers}, $\partial_t H_i^*+D_i L_nH_i^*>0$ at contact, a contradiction. Translation invariance gives the assertion for an arbitrary centre.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:resident}\,\textup{(ii)}]
For \eqref{eq:resident-data}, $z(0,\cdot)=(u_0,0)$. Fix the constants of Lemma~\ref{lem:radial-barriers}, increasing $R_*$ in advance so that $\eta_*=K\omega(R_*)p_*/2\in(0,1)$. Choose $0<q_b\le\bar q$. Since $U(-\infty)=1$, choose $R_+(0)\ge R_*$ so that $U(|x|-R_+(0))>1-q_bp_*/2$ on $\supp u_0$. There $\overline z_1(0,x)>1$, and both components of $\overline z(0,x)$ are positive everywhere. Thus $z(0,x)\ll\overline z(0,x)$ for all $x$, and Lemma~\ref{lem:contact} gives $z(t,x)\ll\overline z(t,x)$ for $t>0$.

For the lower comparison take $R_-(0)=R_*$. By $B_{R_*}^*\le\beta$, $\underline z(0,\cdot)\le(1-2\eta_*)\beta$. Choose $L_*>0$ so that $\underline z(0,x)\ll0$ for $|x|>L_*$, using $Z(+\infty)=0$. If $z(t_0,x)\ge(1-\eta_*)\beta$ on $\overline B_{L_*}(x_0)$, then $z(t_0,x)\gg\underline z(0,x-x_0)$ throughout $\R^n$. Lemma~\ref{lem:contact} gives $z(t_0+\tau,x)\ge\underline z(\tau,x-x_0)$ for $\tau\ge0$. The lower bound tends locally uniformly to $\beta$ because $R_-(\tau)\to\infty$ and $q_-(\tau)\to0$. Conversely, \eqref{eq:successful} supplies the required ball at the origin. The lower comparison applies to every solution with values in $[0,\beta]$ satisfying the ball condition at $t_0$. At $x=x_0$, \eqref{eq:flat} gives $B_{R_-(\tau)}^*(0)=\beta$ and $P_{R_-(\tau)}(0)=p_-$, whence
\begin{equation}\label{eq:seed-centre}
 z(t_0+\tau,x_0)\ge\beta-q_-(\tau)p_-
 \quad\text{for every }\tau\ge0,
\end{equation}
where $q_-$ is independent of $x_0$ and $t_0$. For any fixed such ball, $z(t,\cdot)\to\beta$ uniformly on compact subsets of $\R^n$ as $t\to\infty$.

By \eqref{eq:radii-ode}, $R_\pm'\to c$ and hence $R_\pm(t)/t\to c$ as $t\to\infty$. The integral of $J_0 q_be^{-\lambda_0t}$ is bounded, so
\[
 R_\pm(t)=ct-\kappa_\pm\int_0^t\omega(R_\pm(h))\,dh+O(1),
 \qquad \kappa_-=L_0,\quad\kappa_+=k .
\]
For large $h$ we have $ch/2\le R_\pm(h)\le2ch$. By \eqref{eq:rate} the ratio $\omega(R_\pm(h))/\omega(2+h)$ then lies between two positive constants. Thus the integral is bounded above and below by positive multiples of $H(t)$ up to additive constants. Fix $A_\theta>0$ with $Z_i(-A_\theta)>\theta>Z_i(A_\theta)$ for $i=1,2$. Since $q_\pm\|P\|_\infty\to0$, the upper comparison is less than $\theta$ for $|x|\ge R_+(t)+A_\theta$ at large times. Under \eqref{eq:successful}, $B_R^*\ge A_R$ gives a lower bound above $\theta$ for $|x-x_0|\le R_-(t-t_0)-A_\theta$. This region contains the ball about zero of radius $R_-(t-t_0)-A_\theta-|x_0|$. Since $0\le R_-(t)-R_-(t-t_0)\le3ct_0/2$, both shifts contribute only bounded terms. Choosing $K_1>K_2>0$ and absorbing the bounded terms into $K_3$ gives \eqref{eq:res-upper} and \eqref{eq:res-lower}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:resident}\,\textup{(iii)}]
Part \textup{(i)} shows that successful invasion requires $c>0$. By Lemma~\ref{lem:competitive-comparison}, $u(t,x)\le\widehat u(t)$ and $v(t,x)\ge\widehat v(t)$ for all $x$ and $t\ge0$. Hence \eqref{eq:successful} implies \eqref{eq:invasion-possible}.

Conversely, suppose \eqref{eq:invasion-possible} holds. Choose $T>0$ such that $(\widehat u(T),1-\widehat v(T))\ge(1-\eta_*/2)\beta$. Take a continuous function $\varphi$ of compact support with $0\le\varphi\le1$ and $\varphi=1$ on $B_1$. For $R>0$ let $z^R$ correspond to $(u_0,v_0)=(\varphi(\cdot/R),1)$. At time $T$,
\[
 \lim_{R\to\infty}\sup_{|x|\le L_*}
 \big|z^R(T,x)-(\widehat u(T),1-\widehat v(T))\big|=0 .
\]
Indeed, the initial pairs converge to $(1,1)$ locally uniformly as $R\to\infty$. By \eqref{eq:stable-kernel-bounds} in Lemma~\ref{lem:semigroup}, $\sup_{0<\tau\le T}\int_{|y|>M}p_s(D\tau,y)\,dy=O(DT M^{-2s})$ as $M\to\infty$ in every dimension. Thus the continuity argument of Lemma~\ref{lem:compact-open-flow} applies in $\R^n$. For large $R$ the displayed supremum is below $\eta_*/2$, giving $z^R(T,x)\ge(1-\eta_*)\beta$ on $\overline B_{L_*}$. Part \textup{(ii)} yields \eqref{eq:successful}.
\end{proof}

\subsection{From distant balls to the whole space}
\begin{proof}[Proof of Theorem~\ref{thm:aligned}]
If $r>1$, choose $h>0$ so small that $\Pi_1>1-\eta_*/2$ on $[h/2,2h]$, using \eqref{eq:profile-explicit}. If $r=1$ and $A_2<k_1A_1$, use \eqref{eq:orbit-end} to choose $h>0$ with $\mathcal P_1>1-\eta_*/2$ and $\mathcal P_2<\eta_*/2$ on the same interval. For each $x$ with $|x|$ sufficiently large, \eqref{eq:outer-main} or \eqref{eq:equal-profile} gives $z(t_x,y)\ge(1-\eta_*)\beta$ for $|y-x|\le L_*$ at time
\[
 t_x=\frac{m}{\rho}\log(|x|/h).
\]
Indeed $\ell(t_x)=|x|/h$ and $|x|/2\le |y|\le2|x|$ for $|x|\ge2L_*$ and $|y-x|\le L_*$. Fix one such $x$. Since $0\le z\le\beta$, we may start the lower comparison from the proof of Theorem~\ref{thm:resident}\,\textup{(ii)} at time $t_x$ with centre $x$. Its locally uniform convergence to $\beta$ gives \eqref{eq:successful}.

Now take $t_j\to\infty$ with $|x_j|/\ell(t_j)\to0$. For bounded $x_j$ local convergence applies. Along a subsequence with $|x_j|\to\infty$ we have
\[
 t_j-t_{x_j}=\frac m\rho\log\frac{h\ell(t_j)}{|x_j|}\to\infty.
\]
By \eqref{eq:seed-centre}, $0\le\beta-z(t_j,x_j)\le q_-(t_j-t_{x_j})p_-\to0$, since $q_-$ is independent of $x_j$ and $t_{x_j}$. Every subsequence has a further subsequence with $x_j$ bounded or $|x_j|\to\infty$, so $z(t_j,x_j)\to\beta$ along the full sequence. Uniform convergence away from the rescaled origin follows from \eqref{eq:outer-main} or \eqref{eq:equal-profile}. Any sequence with profile error bounded away from zero must therefore have $|x_j|/\ell(t_j)\to0$, contradicting the limit just proved. This gives \eqref{eq:aligned-equal} and the first limit in \eqref{eq:aligned}. Since $\Pi_1(l_{1,\theta}-\varepsilon)>\theta>\Pi_1(l_{1,\theta}+\varepsilon)$, monotonicity of $\Pi_1$ yields both inclusions.

Finally take $r>1$ and choose $1/m<\sigma<r/m$. On $|x|\le e^{\sigma t}$ the first component tends uniformly to one. For $\gamma_0=(b-1)/2$ it follows that $1-bu\le-\gamma_0$ there at large times. On the complement, \eqref{eq:outer-global-bounds} gives $v\le C_{24}e^{-(m\sigma-1)t}$. Hence globally,
\[
 v_t+Lv+\gamma_0 v\le (1+\gamma_0) C_{24}e^{-(m\sigma-1)t}
 \quad\text{for all sufficiently large }t .
\]
Fix $T$ so that the inequality holds for $t\ge T$. Let $y$ solve $y'+\gamma_0 y=(1+\gamma_0)C_{24}e^{-(m\sigma-1)t}$ with $y(T)=1$. By Lemma~\ref{lem:linear-comparison}, $v(t,x)\le y(t)$ for $t\ge T$. For $0<\gamma<\min\{\gamma_0,m\sigma-1\}$, the equation for $e^{\gamma t}y(t)$ has positive damping $\gamma_0-\gamma$ and bounded forcing. Hence $e^{\gamma t}y(t)$ is bounded. Increasing $C_{2}$ to cover $[0,T]$ yields \eqref{eq:aligned}.
\end{proof}

\subsection{Convergence to two translates in one dimension}
Assume $n=1$, $\nu>1$, $c>0$, \eqref{eq:resident-data} and \eqref{eq:successful}. By \eqref{eq:rate}, $\int_2^\infty\omega(R)\,dR=\int_2^\infty R^{-\nu}\,dR<\infty$. Write $Z_h(\xi)=Z(\xi-h)$ for $h,\xi\in\R$. For $\sigma\in\R$ let $(\mathcal T_\sigma W)(t,\xi)=W(t+\sigma,\xi)$ whenever the right side is defined. As in \eqref{eq:entire-mild}, an entire mild solution satisfies the integral equation on every finite time interval. In the moving frame this means that $(t,x)\mapsto W(t,x-ct)$ is an entire mild solution of \eqref{eq:wave-cooperative-system}.

\begin{lemma}\label{lem:frame}
Let $W$ be an entire mild solution in the moving frame. By Lemma~\ref{lem:smooth} it satisfies
\[
 W_t+\mathcal D L_1W-c W_\xi=F(W)
 \quad\text{for }(t,\xi)\in\R^2 .
\]
Suppose $Z_{h_1}(\xi)\le W(t,\xi)\le Z_{h_2}(\xi)$ for all $(t,\xi)\in\R^2$, where $h_1\le h_2$ are fixed. Then the closure of $\{\mathcal T_\sigma W:\sigma\in\R\}$ for locally uniform convergence on $\R^2$ contains $Z_h$ for some $h\in[h_1,h_2]$.
\end{lemma}
\begin{proof}
Denote this closure by $\mathcal K$. For any $\sigma\in\R$, the function $(t,x)\mapsto W(t+\sigma,x-ct)$ solves the cooperative system in the original frame. On each finite time interval, start its mild formula one unit before the left endpoint. The moduli in \eqref{eq:spatial-modulus} and \eqref{eq:temporal-modulus} are independent of $\sigma$. Returning to the moving frame replaces a time increment of size $\eta$ by a time increment and a spatial shift of size $c\eta$. Thus the compactness and limit argument of Lemma~\ref{lem:compactness} gives a compact set $\mathcal K$ of entire solutions between $Z_{h_1}$ and $Z_{h_2}$. They are classical by Lemma~\ref{lem:smooth}.

Let $h_*=\min\{h:W(t,\xi)\le Z_h(\xi)\text{ for all }(t,\xi)\in\R^2\}$. The upper bound puts $h_2$ in this closed set, and the lower bound excludes $h<h_1$. For $h\in[h_1-1,h_2+1]$ it suffices to test the order on one fixed interval $|\xi|\le M$ for all $t$. Indeed, take the weight $P$ and $\lambda>0$ from Lemma~\ref{lem:slide}. Choose $M>2$ so large that $|D_iL_1P_i(\xi)|\le\lambda$ for $|\xi|>M$. Increase $M$ until $DF(y)P(\xi)\le-3\lambda\beta$ along the segment joining $W(t,\xi)$ and $Z_h(\xi)$ there. The bounds by $Z_{h_1}$ and $Z_{h_2}$ allow the same $M$ for all $t,h$ in these ranges.

Suppose $W\le Z_h$ for $|\xi|\le M$ at all times and $\mu=\sup_{i,t,\xi}(W_i(t,\xi)-Z_{h,i}(\xi))/P_i(\xi)>0$. Uniform convergence to the end states confines a maximising sequence $(i_j,t_j,\xi_j)$ to a bounded spatial interval. Pass to a subsequence with $i_j=i$, $\xi_j\to\xi_0$ and $\mathcal T_{t_j}W\to\widetilde W\in\mathcal K$ locally uniformly. The maximum for $\widetilde W$ occurs at $(0,\xi_0)$ with $|\xi_0|>M$. Here $\widetilde W_i-Z_{h,i}-\mu P_i$ has a global maximum of zero. The time derivative vanishes, and the drift difference vanishes since $P_i$ is constant near $\xi_0$. As in \eqref{eq:slide-diff}, the diffusion difference is at least $-\lambda\mu$ and the reaction difference at most $-3\lambda\mu$, a contradiction.

There are $t_j\in\R$, $\xi_j\in[-M,M]$ and a fixed component $i$ such that $Z_{h_*,i}(\xi_j)-W_i(t_j,\xi_j)\to0$. Otherwise a positive uniform gap on $\R\times[-M,M]$ would permit a smaller shift. Passing to a subsequence with $\xi_j\to\xi_0$ and $\mathcal T_{t_j}W\to W^*\in\mathcal K$ gives $W^*\le Z_{h_*}$ with contact in component $i$ at $(0,\xi_0)$. The time and space derivatives of $Z_{h_*,i}-W_i^*$ vanish there. Its fractional Laplacian is nonpositive, whereas the corresponding reaction difference is nonnegative by cooperation. Equality in the equation forces $Z_{h_*,i}=W_i^*(0,\cdot)$ on $\R$. The strictly positive off-diagonal derivative in the open square then gives equality of the other component at every spatial point at time zero. Forward uniqueness gives $W^*(t,\cdot)=Z_{h_*}$ for $t\ge0$. Since $\mathcal K$ is closed and invariant under $\mathcal T_\sigma$, the limit of $\mathcal T_\sigma W^*$ as $\sigma\to\infty$ belongs to $\mathcal K$ and equals $Z_{h_*}$ for all $t\in\R$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:phase}]
For $t\ge0$, $\xi\in\R$, put
\[
 W^+(t,\xi)=z(t,ct+\xi),\qquad W^-(t,\xi)=z(t,-ct-\xi).
\]
By reflection invariance, both functions satisfy the equation in Lemma~\ref{lem:frame} for $t>0$. Let $\Omega$ consist of the locally uniform limits on $\R^2$ of $(\mathcal T_{t_j}W^+,\mathcal T_{t_j}W^-)$ along common sequences $t_j\to\infty$. Lemma~\ref{lem:compactness}, first at $ct_j$ and then at $-ct_j$ along the same subsequence, gives a limit pair after extraction. To see compactness of $\Omega$, approximate the $j$th member of any sequence in $\Omega$ within $1/j$ on $[-j,j]^2$ by an original pair translated by some $t_j>2j$. Applying the preceding extraction to these approximations gives a convergent subsequence of the chosen members with limit in $\Omega$. Replacing $t_j$ by $t_j+\sigma$ shows that $\Omega$ is invariant under simultaneous translation by any $\sigma\in\R$.

By \eqref{eq:radii-ode} and integrability of $\omega$, the quantities $R_+(t)-ct$ and $R_-(t-t_0)-ct$ are bounded and $q_\pm\to0$. On bounded intervals of either moving coordinate the cutoff in $B_R^*$ eventually equals one. Thus \eqref{eq:two-comparisons}, allowing for the fixed centre $x_0$ of the lower comparison, bounds both entries of each pair in $\Omega$ between fixed translates of $Z$ for all times. Apply Lemma~\ref{lem:frame} to the first entry of a pair in $\Omega$. Compactness and invariance give a subsequence of the same translations along which the second entry converges, so $\Omega$ contains a pair with stationary first entry $Z_{h_+}$. Apply the lemma to the second entry of this pair. All further time translations leave $Z_{h_+}$ fixed. We obtain $(Z_{h_+},Z_{h_-})\in\Omega$ for some $h_+,h_-\in\R$.

Write $x_*=(h_+-h_-)/2$ and $h_*=(h_++h_-)/2$. Along the times $t_j$ realising this joint limit,
\begin{equation}\label{eq:phase-subseq}
 \delta_j=\sup_{x\in\R}|z(t_j,x)-Z(|x-x_*|-ct_j-h_*)|\to0 .
\end{equation}
Given $\varepsilon>0$, first choose $M$ large. By \eqref{eq:two-comparisons}, the bounded radius errors and the end states of $Z$, both functions in \eqref{eq:phase-subseq} are within $\varepsilon$ of $\beta$ for $|x|\le ct_j-M$ and of zero for $|x|\ge ct_j+M$ for all large $j$. On the two remaining intervals $\big||x|-ct_j\big|\le M$, the comparison profile equals $Z_{h_+}(x-ct_j)$ on the right and $Z_{h_-}(-x-ct_j)$ on the left. For this fixed $M$, joint convergence bounds the error there by $\varepsilon$ for large $j$. Thus $\limsup_j\delta_j\le2\varepsilon$.

To extend \eqref{eq:phase-subseq} to all large times, we restart the comparisons at $t_j$ and bound the accumulated change of the two radii relative to motion at speed $c$. Keep the upper equation in \eqref{eq:radii-ode} and modify the lower one to
\[
 q_-=K\omega(R_-)+q_b e^{-\lambda_0 t},\qquad
 R_-'=c-L_0\omega(R_-)-J_1 q_b e^{-\lambda_0 t},
\]
where $J_1g_{A_0}>C_{54}$. On $\big||x|-R_-\big|\le A_0$ the additional speed term in \eqref{eq:perturb} is at most $-J_1g_{A_0}q_be^{-\lambda_0t}$ in each component, which absorbs $C_{54}q_be^{-\lambda_0t}$. Outside this region, $\partial_R B_{R_-}^*\ge0$ and $\mathcal L_{-,i}\ge\lambda$ by \eqref{eq:end}, so both corrections preserve the strict lower inequality. Taking $q_b$ small and the initial radius large gives $|R_-'-c|\le c/2$ and $|q_-'|\le\lambda q_-$ as in Lemma~\ref{lem:radial-barriers}.

Measure elapsed time by $\tau=t-t_j$. Start both comparisons at $\tau=0$ with centre $x_*$ and radius $R_j=ct_j+h_*$. By \eqref{eq:flat} and \eqref{eq:wave-tails}, $\|B_{R_j}^*-A_{R_j}\|_\infty\le C_{56}R_j^{-\nu}$. Choose $q_b=2(\delta_j+C_{56}R_j^{-\nu}+1/j)/p_*$. Then $q_b\to0$ as $j\to\infty$, and $q_bp_*>\delta_j+C_{56}R_j^{-\nu}$ gives strict initial order on both sides by \eqref{eq:phase-subseq}. Since $R_\pm'(\tau)\ge c/2$ and $\omega(R)=R^{-\nu}$, integration gives
\[
 \sup_{\tau\ge0}|R_\pm(\tau)-R_j-c\tau|
 \le C_{57}\left(q_b+\int_{R_j}^\infty R^{-\nu}\,dR\right)\to0.
\]
For $\tau\ge0$, $q_\pm(\tau)\le(K+\varepsilon_0)R_j^{-\nu}+q_b$ and $\|B_{R_-(\tau)}^*-A_{R_-(\tau)}\|_\infty\le C_{56}R_j^{-\nu}$. Both bounds vanish as $j\to\infty$. The profile displacement is at most $\|Z'\|_\infty|R_\pm(\tau)-R_j-c\tau|$, which also tends to zero uniformly in $\tau$ since $\nu>1$. For each $j$, $z(t_j,\cdot)$ vanishes at infinity by the mild formula and \eqref{eq:resident-data}. Lemma~\ref{lem:contact} therefore gives \eqref{eq:phase} uniformly for $t\ge t_j$ as $j\to\infty$. Evaluating at $x=ct$ and $x=-ct$ gives the limits $Z_1(-h_+)$ and $Z_1(-h_-)$ of $z_1$, respectively. Since $Z_1$ is strictly decreasing, these values determine $h_+,h_-$ and hence $x_*,h_*$ uniquely.
\end{proof}

\end{document}